\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[hmargin=27mm,vmargin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{
  pdftitle={Biquandles and switch algebras: Progress on Problems 10 and 28 of Fenn, Ilyutko, Kauffman and Manturov},
  pdfauthor={Danil Pokulevskii},
  pdfsubject={Virtual links, set-theoretic braid solutions and free algebraic structures},
  pdfkeywords={biquandles, virtual links, switch algebras, skew braces, Yang-Baxter equation, residual finiteness}
}
\newcommand{\FB}{\mathrm{FB}}
\newcommand{\FQ}{\mathrm{FQ}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Sym}{Sym}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Fix}{\operatorname{Fix}}
\begin{document}
\title{Biquandles and switch algebras: Progress on Problems 10 and 28 of Fenn, Ilyutko, Kauffman and Manturov}
\author{Danil Pokulevskii\\[3pt]\small Novosibirsk State Technical University, Novosibirsk, Russia\\\small ORCID: \href{https://orcid.org/0009-0005-9873-1294}{0009-0005-9873-1294}}
\date{December 13, 2026}
\maketitle
\begin{abstract}
We examine two multipart problems from the 2014 list of Fenn, Ilyutko, Kauffman and Manturov. An injective set-theoretic braid solution with surjective translations has bijective translations if its fixed pairs project onto either coordinate. Thus weak and strong biquandles coincide under the original axioms. The proposed counterexample in Stanovsk\'y's author manuscript fails injectivity. The obstruction to classifying split links follows from earlier work.

For the fundamental switch algebra with \(A,B,A-1\) invertible, we give a skew Laurent presentation retaining a nonscalar parameter. Over any field the algebra is a domain with scalar center, is neither left nor right Noetherian, and has enough finite-dimensional simple modules to separate elements. Over algebraically closed fields we classify finite-dimensional simple representations with simple spectrum of \(B\) and recover the scalar-parameter case from quantum Weyl theory.

A permutation table gives an explicit free biquandle with the universal property for all biquandle targets. Its associated quandle is free on the table, and word comparison is effective for finitely many generators. Finite table completions yield residual finiteness of unrestricted free skew left braces and free biquandles. We also give a marked path model in a lifted link exterior. For partial biquandles, existence of a free object depends on whether morphisms must reflect definedness.
\end{abstract}

\section{Introduction}
The two problems in the survey of Fenn, Ilyutko, Kauffman and Manturov \cite{FIKM} ask how much information biquandles retain about links, how their axioms are related, and how to construct them explicitly. A distinction made in the original axioms affects several of these questions. Fenn, Jordan-Santana and Kauffman \cite[Definitions~2.1, 4.2 and 4.8]{FJK} require a switch to be a permutation satisfying the braid equation. In a strong birack the translations are bijective, whereas in a weak birack they need only be surjective. A weak biquandle also has fixed pairs covering both coordinates. Stanovsk\'y \cite{Stanovsky} proposed an infinite example separating the weak and strong notions. We show why the example does not have a bijective switch and prove that, with these axioms, the two categories coincide. Consequently a single construction of the free biquandle suffices for both.

The word \emph{free} leads to two different questions. For total biquandles the issue is to describe the free object, not simply to show that one exists. Our description separates the permutation data from free group reduction, an approach that also gives finite separating targets. For partial biquandles, even existence depends on which maps are allowed. A third question concerns the geometry of the fundamental biquandle. Here we retain a marking given by a diagram presentation; constructing the marking does not require knowing the underlying fundamental biquandle.

\paragraph{Reading the original problems.}
We label the three consecutive paragraphs of Problem~10 on pp.~25--26 and the three requests of Problem~28 on p.~31 of the arXiv version of \cite{FIKM} as A, B and C in their original order. These letters are not in the survey. In particular 10A refers to \emph{links}, not only knots; the survey lists 10B as answered, by reference to \cite{Stanovsky}; and 10C asks for more information about an algebra, not a yes/no verdict. Problem~28 specifies neither a geometric category in (B) nor a morphism convention in (C).

\begin{description}
\item[10A.] Does the fundamental biquandle classify virtual links up to the stated mirror symmetry? No, for split classical links, by an elementary consequence of prior results.
\item[10B.] Can a historical weak biquandle fail to be strong? No, by the automatic non-degeneracy theorem below. We examine the example in the available author manuscript.
\item[10C.] Study the two-generator fundamental switch algebra. We describe a nonscalar localization and separation by finite-dimensional simple modules. The scalar case follows from earlier work; a simple-spectrum description allows nonscalar parameters.
\item[28A.] Describe the free biquandle. We give an explicit normal-form construction, distinguishing earlier free-object existence and the free post-group machinery from the particular associated-quandle model and universal-property proof.
\item[28B.] Explain the fundamental biquandle of a knot topologically. Alongside Nikonov's earlier description by invariant colourings, we give a marked surface-cover path model. We do not obtain an unmarked model in the original exterior.
\item[28C.] Determine whether a free partial biquandle exists. We give opposite answers for two precisely specified morphism categories.
\end{description}
The sections are ordered by these six labels. The weak--strong theorem also explains why the free and fundamental total objects in the historical weak category need no separate construction.

\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Problem 10A: non-completeness for virtual links}\label{sec:noncomplete}

The first question of Problem 10 in \cite[pp.~25--26 of the arXiv version]{FIKM} asks whether the fundamental biquandle classifies virtual \emph{links} up to mirror images. The same paragraph recalls invariance under the orientation-reversed mirror, with the mirror perpendicular to the diagram plane. Write \(m(K)\) for this operation. The following elementary obstruction uses the literal scope of the question; it is not an assertion about the one-component or nonsplit variants.

\begin{lemma}
For a split disjoint union \(L=L_1\sqcup L_2\), represented by diagrams in disjoint disks, the fundamental biquandle is the coproduct
\[
 BQ(L)\cong BQ(L_1)\amalg BQ(L_2)
\]
in the category of biquandles.
\end{lemma}
\begin{proof}
The semiarc presentation of the union consists of the two presentations with disjoint generating sets and no additional crossing relations. Thus for every target \(C\), restriction of maps gives a natural bijection
\[
 \operatorname{Hom}(BQ(L),C)
 \cong
 \operatorname{Hom}(BQ(L_1),C)\times
 \operatorname{Hom}(BQ(L_2),C).
\]
This is the universal property of a coproduct. By the collapse theorem the same assertion holds in the historical weak category.
\end{proof}

\begin{theorem}\label{thm:split-counterexample}
There exist two classical two-component links, viewed as virtual links, with isomorphic full fundamental biquandles but inequivalent even after allowing global mirror images and orientation reversals. In fact, for every \(n\geq2\), there are at least \(\lfloor n/2\rfloor+1\) such inequivalent \(n\)-component links sharing a fundamental biquandle.
\end{theorem}
\begin{proof}
Let \(K\) be a right-handed trefoil. Its mirror \(m(K)\) with orientation reversed has the same fundamental biquandle, by the symmetry recalled in \cite[Problem 10]{FIKM}. Equivalently, the classical fundamental quandle has this symmetry, and the functorial reconstruction theorem of Ishikawa \cite{ish20} implies the same for \(BQ\). For \(0\leq j\leq \lfloor n/2\rfloor\) form the split union \(L_j\) of \(n-j\) copies of \(K\) and \(j\) copies of \(m(K)\). The coproduct lemma gives
\[
 BQ(L_j)\cong \coprod_{i=1}^{n}BQ(K).
\]
Deleting all components but one is compatible with generalized Reidemeister moves; hence an equivalence of virtual links induces a bijection of their multisets of component virtual-knot types. The Jones polynomial distinguishes the two trefoil handednesses: in one standard convention the two polynomials are \(t+t^3-t^4\) and \(t^{-1}+t^{-3}-t^{-4}\). Reversing the orientation of a single knot does not change this polynomial, and globally mirroring the link interchanges the handedness of every component. Thus \(L_j\) and \(L_{j'}\) can be equivalent up to these global symmetries only if \(j'=j\) or \(j'=n-j\). In the indicated range this forces \(j'=j\). In particular \(K\sqcup K\) and \(K\sqcup m(K)\) give the two-component counterexample.
\end{proof}

\paragraph{Priority and scope.}
This is a direct consequence of known facts, rather than a claim of a new completeness obstruction. Traldi \cite[p.~5 of the preprint]{Traldi} explicitly observes that independently replacing a split portion of a classical link by its orientation-reversed mirror preserves the full fundamental quandle. The functorial reconstruction of the classical fundamental biquandle from the quandle in \cite{ish20}, also discussed in \cite{IT}, transfers that obstruction to fundamental biquandles. The coproduct argument makes the literal negative answer self-contained apart from the standard mirror symmetry already acknowledged in the question and chirality of the trefoil. It does not settle completeness for single virtual knots or nonsplit virtual links. In particular, the conjecture as stated for oriented virtual knots in Nelson--Sakurai \cite[Section~1]{NS25} is not refuted by these split-link examples.

\section{Problem 10B: automatic non-degeneracy}
\subsection{Fixed-pair transport}
Write \(R(a,b)=(\lambda_a(b),\rho_b(a))\) for a map \(R:X^2\to X^2\). Put \(R_1=R\times\mathrm{id}_X\) and \(R_2=\mathrm{id}_X\times R\). The braid equation is \(R_1R_2R_1=R_2R_1R_2\). Injectivity here means injectivity of \(R\) itself, not injectivity of the canonical map into the structure group.
\begin{lemma}\label{lem:transport}
If \(R\) satisfies the braid equation and
\[
 R(a,b)=(a,b),\quad R(b,z)=(y,w),\quad R(a,y)=(u,v),
\]
then \(R(v,w)=(v,w)\).
\end{lemma}
\begin{proof}
The first braid word sends \((a,b,z)\) successively to
\((a,b,z)\), \((a,y,w)\), and \((u,v,w)\). The second sends it to
\((a,y,w)\), \((u,v,w)\), and \((u,R(v,w))\). Comparing the last triples proves the claim.
\end{proof}
The opposite solution \(\tau R\tau\), where \(\tau(a,b)=(b,a)\), satisfies the braid equation by conjugation by the reversal of three coordinates. Its left and right translations exchange roles.

\subsection{The automatic non-degeneracy theorem}
\begin{theorem}\label{thm:main}
Let \(R:X^2\to X^2\) be an injective braid solution. Assume all translations \(\lambda_a,\rho_b\) are surjective and at least one coordinate projection \(\Fix(R)\to X\) is surjective. Then there exists a permutation \(k:X\to X\) such that
\[
 \Fix(R)=\{(a,k(a)):a\in X\}.
\]
All translations are bijective, and so is \(R\). In fact
\begin{equation}\label{eq:transport}
 \rho_z(b)=k\bigl(\rho_{\lambda_b(z)}(k^{-1}(b))\bigr).
\end{equation}
For \(y,w\in X\), set \(b=k\rho_y^{-1}k^{-1}(w)\). Then
\begin{equation}\label{eq:inverse}
 R^{-1}(y,w)=(b,\lambda_b^{-1}(y)).
\end{equation}
\end{theorem}
\begin{proof}
By passing to the opposite solution if needed, suppose the second projection is onto. For each \(b\) choose a fixed pair \((a,b)\). Choose \(z\) with \(\lambda_b(z)=b\), and write \(R(b,z)=(b,w)\). Lemma~\ref{lem:transport} gives \(R(b,w)=(b,w)\). Thus the first projection is onto as well.

Suppose \((a,b)\) and \((a,c)\) are fixed. Choose \(z\) with \(\lambda_b(z)=c\), and write \(R(b,z)=(c,d)\). The lemma gives \(R(c,d)=(c,d)\). Since \(R(b,z)=R(c,d)\), injectivity gives \(b=c\). Applying the same argument to the opposite solution gives uniqueness in the other coordinate. The fixed pairs therefore form the graph of a permutation \(k\).

Fix \(b,z\), put \(a=k^{-1}(b)\), and write \(y=\lambda_b(z)\), \(w=\rho_z(b)\). The lemma says \((\rho_y(a),w)\) is fixed. This proves \eqref{eq:transport}. If \(\lambda_b(z)=\lambda_b(z')\), equation \eqref{eq:transport} yields \(\rho_z(b)=\rho_{z'}(b)\), and injectivity gives \(z=z'\). Thus each \(\lambda_b\) is bijective. The opposite solution gives bijectivity of each \(\rho_y\).

For any \(y,w\), choose \(b=k\rho_y^{-1}k^{-1}(w)\) and \(z=\lambda_b^{-1}(y)\). Equation \eqref{eq:transport} yields \(\rho_z(b)=w\). Hence \(R(b,z)=(y,w)\), proving surjectivity and \eqref{eq:inverse}.
\end{proof}

\subsection{Historical definitions and categorical consequences}
\begin{corollary}
Every weak biquandle in the sense of \cite{FJK}, Definitions 2.1, 4.2, 4.8, is strong. The same holds for the axioms of \cite{FIKM}, Section 5.1.
\end{corollary}
\begin{proof}
For \cite{FJK}, write \(R(a,b)=(b_a,a^b)\). Definition 4.2 gives surjectivity of the translations and Definition 4.8 gives fixed pairs \((x,a)\), \((a,y)\) for every \(a\). Definition 2.1 makes the switch bijective. The theorem gives the strong conditions, including uniqueness of the fixed pairs (compare Definition 4.6).

For \cite{FIKM}, use the same unbarred switch. In the four-axiom definition on p.~13 of the arXiv version, axiom 2 makes the barred switch its inverse, and axiom 4 gives the braid equation. The equations \(x_b=a,\ t^a=b\) in axiom 3 give surjectivity of both translations. Axiom 1 includes \(x=a_x,\ a=x^a\), so that \((x,a)\) is fixed. The second projection alone is sufficient by Theorem~\ref{thm:main}. Now \(x_b=a,\ t^a=b\) determine \(x,t\) uniquely, and \(y=b^x,\ z=a_t\) determine the remaining two witnesses. Existence was already assumed. This proves strength in the sense of axiom 3.
\end{proof}
\begin{corollary}
The historical weak and strong categories with switch-preserving morphisms coincide. In particular a free strong biquandle is also free among historical weak biquandles.
\end{corollary}
\begin{proof}
Every map preserving the switch preserves the binary operations, their divisions by uniqueness, the inverse switch by intertwining, and the kink by uniqueness of the fixed pairs. Thus the same maps occur in both categories.
\end{proof}

\begin{corollary}
For every historical weak biquandle, transport of a coloring along a specified sequence of Reidemeister moves between virtual link diagrams is unique and bijective.
\end{corollary}
\begin{proof}
Apply the strong-biquandle coloring theorem of \cite[Theorem 6.12]{FJK} after the preceding identification of categories. The weaker existence-only assertion in the discussion following that theorem can therefore be strengthened to uniqueness. No independence of the chosen sequence of moves is asserted.
\end{proof}
In particular the discussion of free and fundamental biquandles in \cite[pp.~171--172]{FJK} does not require arbitrary choices of witnesses for the simultaneous fixed-pair equations: the witness is unique. The usual strong signature with division operations gives the same category, hence the same free objects and presentations. This does not imply uniqueness of solutions of an isolated fixed-point equation without the other required equality, nor closure of arbitrary two-operation subsets under division.

\subsection{The example in the available manuscript of Stanovsk\'y}
The public author manuscript \cite{Stanovsky}, pp.~1 and 3, requires a switch to be a permutation of \(X^2\) and proposes on the Pr\"ufer \(p\)-group \(M=C_{p^\infty}\) the operations
\[
 a\circ b=(1-p)a+pb,\qquad a*b=b.
\]
In its switch convention the resulting map is
\[
 S(a,b)=(a\circ b,b*a)=((1-p)a+pb,a).
\]
Choose \(0\ne h\in M\) with \(ph=0\), for example \(1/p+\mathbb Z\) in the realization inside \(\mathbb Q/\mathbb Z\). Then \(S(a,b+h)=S(a,b)\), although \(b+h\ne b\). This is not a switch. The same objection applies to the proposed module construction whenever the indicated endomorphism has nontrivial kernel.

Nevertheless the example establishes that global injectivity cannot be omitted from Theorem~\ref{thm:main}. Write \(A(a,b)=(1-p)a+pb\). The identity
\[
 A(A(a,b),A(a,c))=A(a,A(b,c))
\]
gives the braid equation for \(S(a,b)=(A(a,b),a)\). Its left translations are surjective because multiplication by \(p\) is onto, and its right translations are identities. Every diagonal pair is fixed. It is even globally surjective: \(S(a,b)=(u,v)\) reduces to \(a=v,\ pb=u-(1-p)v\). Thus among our hypotheses only global injectivity fails. Likewise, the identity map of \(X^2\) for \(|X|>1\) shows that local surjectivity cannot simply be dropped: it is bijective and satisfies the braid equation, with all pairs fixed, but has constant translations.

The objection above concerns the author manuscript, not a separately verified copy of the final typeset journal article. The other theorem in \cite{Stanovsky}, on equivalence of the two strong-biquandle identities, is not challenged.

\section{Problem 10C: the fundamental switch algebra}\label{sec:switchalgebra}

The last paragraph of Problem 10, continuing on the next page, asks for further information about the fundamental algebra of Budden and Fenn \cite{BF}. It is an open-ended request rather than a specified yes/no conjecture. We describe its universal coefficient ring and show that finite-dimensional simple representations separate elements. We recall the scalar case and classify simple modules on the simple-spectrum stratum over algebraically closed fields.

Fix a commutative unital base ring \(k\). Let \(\mathcal F_k\) denote the universal unital \(k\)-algebra with units \(A,B,A-1\) and the relation
\[
 [B,(A-1)(A,B)]=0,\qquad
 (A,B)=A^{-1}B^{-1}AB,\quad [U,V]=UV-VU.
\]
We include commuting specializations in the universal algebra; the condition that images of \(A,B\) do not commute is an additional condition on representations, not an algebra relation.

\begin{theorem}\label{thm:skewlaurent}
Put
\[
 x=A^{-1},\qquad q=-(A-1)(A,B).
\]
Let \(R_0=k\langle q,q^{-1},x\mid qq^{-1}=q^{-1}q=1\rangle\) and let
\(\sigma\) be its automorphism determined by
\[
 \sigma(q)=q,\qquad \sigma(x)=1+qx.
\]
Write \(x_n=\sigma^n(x)\) for \(n\in\mathbb Z\), and let \(R\) be the universal algebra obtained from \(R_0\) by adjoining two-sided inverses of all \(x_n\). Then \(\sigma\) extends to an automorphism of \(R\), and
\[
 \mathcal F_k\cong R[B,B^{-1};\sigma],
 \qquad Br=\sigma(r)B\quad(r\in R).
\]
In particular each element of \(\mathcal F_k\) has a unique finite Laurent expansion \(\sum_i r_i B^i\), with \(r_i\in R\).
\end{theorem}
\begin{proof}
In the original algebra \(q\) is a unit commuting with \(B\).
Its definition rewrites as
\[
 q=-(1-x)B^{-1}x^{-1}B,
 \qquad q B^{-1}xB=x-1.
\]
Conjugating the latter equation by \(B\) gives
\[
 BxB^{-1}=1+qx,\qquad BqB^{-1}=q.
\]
Conversely suppose \(x,1-x,q,B\) are units satisfying these two conjugation equations. Conjugating the first by \(B^{-1}\) gives
\(x=1+qB^{-1}xB\), hence
\((1-x)B^{-1}x^{-1}B=-q\).
The substitutions \(A=x^{-1}\), \(A-1=x^{-1}(1-x)\) recover the original relation and unit conditions. Thus these are mutually inverse changes of presentation. The element \(q\) is exactly the parameter \(Q=(1-A)(1-D)\) used by Fenn \cite[Lemma~2.2 of arXiv:math/0506393v2]{FennQ} in the comparison with the Burau switch, since \(D=1-(A,B)\). Fenn and Turaev \cite[Lemma~6.7 and proof of Lemma~6.8(c), arXiv:math/0610481v1]{FennTuraev} explicitly use the same affine equation in the scalar-parameter setting, and their Lemma~4.3 uses a skew Laurent ring with a commutative rational-function coefficient field to study the quantum Weyl algebra. We claim neither the substitution nor the skew Laurent technique itself as new; the present theorem concerns the universal nonscalar coefficient ring and its exact localization.

The inverse of \(\sigma\) fixes \(q\) and takes \(x\) to \(q^{-1}(x-1)\). Hence it is an automorphism of \(R_0\). Its action shifts the indexed set of elements \(x_n\), so the universal property of adjoining their inverses extends \(\sigma\) and its inverse to \(R\). In particular \(1-x=-q x_{-1}\) is a unit in \(R\). No commutative or Ore localization of \(R_0\) is assumed here.

In \(\mathcal F_k\), every \(x_n=B^n x B^{-n}\) is a unit. The map \(R_0\to\mathcal F_k\) therefore extends to \(R\) and intertwines \(\sigma\) with conjugation by \(B\). The universal property of the skew Laurent algebra gives a homomorphism
\(R[B^{\pm1};\sigma]\to\mathcal F_k\).
Conversely in this skew Laurent algebra the units \(x,1-x,q,B\) satisfy the displayed conjugation equations, so the inverse substitution gives
\(\mathcal F_k\to R[B^{\pm1};\sigma]\).
The maps fix the original generators in one composite and \(x,q,B\) and every specified inverse in the other. They are inverse homomorphisms. The Laurent expansion is unique by the construction of the skew Laurent algebra as the direct sum of copies \(RB^i\), with multiplication \((rB^i)(sB^j)=r\sigma^i(s)B^{i+j}\).
\end{proof}

The iterates are explicit: \(x_n=q^n x+s_n(q)\), where \(s_0=0\) and \(s_{n+1}=1+qs_n\) for all integers \(n\). This is a relative normal form with coefficients in a universal localization. Over a computable field the series model below gives one algorithm for deciding equality of coefficient expressions (Theorems~\ref{thm:center-domain} and~\ref{thm:allchar}).

\subsection{Scalar-parameter quotients}\label{sec:scalar}

For the following statements let \(k\) be an algebraically closed field of arbitrary characteristic and \(c\in k^\times\). In the quotient by \(q-c\), the coefficient ring becomes the ordinary localization
\[
 R_c=k[x,(c^n x+s_n(c))^{-1}:n\in\mathbb Z].
\]
The quotient is \(R_c[B^{\pm1};\sigma_c]\), with
\(\sigma_c(x)=1+cx\), by the same universal-property proof.
Equivalently it is the invertible-generator quantum Weyl algebra studied in \cite[Section~4]{FennTuraev}. Indeed, putting \(U=B,\ V=xB^{-1}\) gives \(UV-cVU=1\) and both generators are units. Conversely \(x=VU,\ B=U\) satisfies \(BxB^{-1}=1+cx\); the element \(x-1\) is invertible because it equals \(cB^{-1}xB\). Thus the substitutions give inverse maps between the scalar quotient and that algebra. 

\paragraph{Relation to the known simple modules.}
Among finite-dimensional simple modules for the ordinary relation \(UV-cVU=1\), keep precisely those on which both \(U,V\) are invertible. This restriction is exact in both directions: any invariant subspace of a finite-dimensional representation on which \(U,V\) are units is stable under their inverses, and the extension is unique. In terms of \(x,B\), one needs \(x,B,1-x\) invertible and \(BxB^{-1}=1+cx\); all remaining inverses follow by conjugation.

For \(c=1\) the trace obstruction in characteristic zero and the central fibres of the first Weyl algebra in characteristic \(p>0\) give the first case below. Indeed the latter algebra is Azumaya over its center, with matrix fibres of degree \(p\) over an algebraically closed field \cite[Proposition~1]{BKK}. The nonzero central values of \(U^p,V^p\) translate to those of \(B^p,x^p-x\), since \(U=B\) and
\[
 V^p U^p=\prod_{j=0}^{p-1}(x-j)=x^p-x.
\]
For \(c\) of infinite order, see \cite[Proposition~2.3, citing Jordan]{Fukuda}; passage between right and left modules here is by finite-dimensional duality. For order \(m>1\), see \cite[Section~1.1 and Proposition~2.6]{HW} for noncommuting pairs and \cite[Section~5]{BavulaQWA} for related localizations; commuting simple pairs are one-dimensional. These cases also fit the weight-module description for generalized Weyl algebras \cite{BavulaGWA,DGO96}, in particular \cite[Theorem~5.8]{DGO96}. In our setting the span of the \(x\)-eigenvectors is nonzero and is stable under \(B^{\pm1}\), hence is the whole simple module. We give the short orbit proof to make the unit restrictions explicit, not as a new classification.

\begin{theorem}\label{thm:scalar-reps}
Up to isomorphism, the finite-dimensional simple representations of the quotient with scalar parameter are as follows.
\begin{enumerate}
\item If \(c=1\) and \(\operatorname{char} k=0\), none exist. If \(c=1\) and \(\operatorname{char} k=p>0\), all finite-dimensional simple representations have dimension \(p\). They are parametrized by \(a\in k\setminus\mathbb F_p\) modulo translation by \(\mathbb F_p\) and \(b\in k^\times\): in a basis \(v_0,\dots,v_{p-1}\),
\[
 xv_j=(a-j)v_j,\qquad
 Bv_j=v_{j+1}\ (j<p-1),\qquad Bv_{p-1}=bv_0 .
\]
Equivalently the central values \(x^p-x=a^p-a\ne0\) and \(B^p=b\ne0\) parametrize these classes.
\item If \(c\ne1\) is not a root of unity, they are all one-dimensional, with \(x=(1-c)^{-1}\) and \(B=b\) for arbitrary \(b\in k^\times\).
\item If \(c\) has finite order \(m>1\), the same one-dimensional representations occur. The other simple representations have dimension \(m\). They are parametrized by a nonzero \(z\in k\) modulo multiplication by \(c\) and a scalar \(b\in k^\times\), subject to
\[
 (1-c)^{-1}+c^jz\notin\{0,1\}
 \qquad (0\leq j<m).
\]
In these representations \(x\) has precisely the displayed \(m\) eigenvalues and \(B^m=b\,\mathrm{id}\); \(B\) cyclically permutes the corresponding eigenlines.
\end{enumerate}
\end{theorem}
\begin{proof}
If \(c=1\) in characteristic zero, taking traces in \(BxB^{-1}=1+x\) contradicts positive dimension. If \(c=1\) in characteristic \(p>0\), the elements \(x^p-x\) and \(B^p\) are central, since the affine action \(x\mapsto x+1\) has order \(p\) and \((x+1)^p-(x+1)=x^p-x\). By Schur's lemma their values on a finite-dimensional simple module are scalars \(\alpha\) and \(b\), respectively. Here \(b\ne0\) because \(B\) is invertible, and \(\alpha\ne0\) because \(x^p-x=\prod_{j\in\mathbb F_p}(x-j)\) and every factor is a unit, being a conjugate of \(x\). The polynomial \(T^p-T-\alpha\) has derivative \(-1\), hence has \(p\) distinct roots, forming the orbit \(a+\mathbb F_p\) for any root \(a\notin\mathbb F_p\). Thus \(x\) is diagonalizable with eigenvalues in this orbit. The identity \(xB=B(x-1)\) transports an eigenvalue \(a\) to \(a-1\). Starting from a nonzero eigenvector \(v_0\) with eigenvalue \(a\), the vectors \(B^jv_0\) for \(0\le j<p\) lie on distinct eigenlines and their span is invariant under the generators and all inverses. Simplicity implies that these vectors form a basis, with the displayed action. Conversely those matrices satisfy the relation, are invertible with \(1-x\) invertible, and any submodule is a sum of the \(p\) eigenlines, invariant under their full cyclic permutation. They are simple; the spectrum orbit and \(B^p=b\) classify them, by cyclic reindexing of the basis. Every \(\alpha\ne0\) occurs since \(k\) is algebraically closed. This proves the first case in both characteristics.

Otherwise set \(u=(1-c)^{-1}\) and \(N=x-u\,\mathrm{id}\). Then \(BNB^{-1}=cN\). If \(c\) is not a root of unity, the finite spectrum of \(N\), being invariant under multiplication by \(c\), is contained in \(\{0\}\). Thus \(N\) is nilpotent. Its nonzero kernel is invariant under \(B,B^{-1}\) and \(x\) and all required inverses. Simplicity forces \(N=0\), and then an eigenline of \(B\) is invariant under all generators and inverses. This proves the second case, including existence because \(u\ne0,1\).

If \(c^m=1\) with \(m>1\) minimal, \(N^m\) commutes with \(x,B\) and their inverses. By Schur's lemma on a finite-dimensional simple module it is a scalar. If this scalar is zero the preceding nilpotent argument applies. Otherwise \(N^m=\alpha\,\mathrm{id}\) with \(\alpha\ne0\); the polynomial \(t^m-\alpha\) has distinct roots, so \(N\) is diagonalizable (in positive characteristic the order \(m\) of a root of unity is prime to that characteristic). An eigenvalue \(z\ne0\) has full orbit of length \(m\), with eigenspaces cycled by \(B\) (in the inverse order since \(N B=c^{-1} B N\)). Also \(B^m\) is central in the image and is a nonzero scalar \(b\). The span of \(v,Bv,\dots,B^{m-1}v\) for any nonzero eigenvector \(v\) is stable under \(B^{\pm1}\), \(x\), and the required inverses, so simplicity forces it to be the entire module. This gives one-dimensional eigenspaces and dimension \(m\). Invertibility of \(x\) and \(1-x\) is exactly the indicated exclusion. Conversely choose a basis \(v_0,\dots,v_{m-1}\) with \(Nv_j=c^{-j}zv_j\), \(Bv_j=v_{j+1}\) for \(j<m-1\), \(Bv_{m-1}=bv_0\). The relation holds, and any invariant subspace for \(N,B\) is a sum of eigenlines and must be either zero or all of them. The conjugation condition supplies the requisite inverses, so the module is simple. Its isomorphism class is determined by the orbit of \(z\) and the scalar \(b\), since a different starting eigenline only cyclically reindexes the basis. Conversely these invariants distinguish the classes.
\end{proof}

Theorem~\ref{thm:scalar-reps} does not classify representations in which \(q\) is nonscalar. Budden--Fenn \cite{BF} classify quaternionic solutions and Fenn \cite{FennQ} extends the study to generalized quaternions. In contrast, Theorem~\ref{thm:skewlaurent} places no scalar restriction on the parameter.

\subsection{Simple representations with simple spectrum of \texorpdfstring{\(B\)}{B}}

We can remove the scalar-parameter restriction on the open matrix stratum where \(B\) has distinct eigenvalues. Continue to work over an algebraically closed field \(k\) of arbitrary characteristic.

\begin{theorem}\label{thm:simple-spectrum}
Let \(d\geq2\). The isomorphism classes of \(d\)-dimensional simple representations of \(\mathcal F_k\) in which \(B\) has \(d\) distinct eigenvalues are parametrized by a cyclically ordered tuple \((b_0,\dots,b_{d-1})\) of distinct elements of \(k^\times\), up to cyclic rotation, and a scalar \(w\in k^\times\), subject to
\[
 w\ne (-1)^d\prod_{i=0}^{d-1}\frac{1}{1-b_i/b_{i-1}} .
\]
Indices are taken modulo \(d\). In a suitable basis \(v_i\), the representation has the form
\[
 Bv_i=b_i v_i,\qquad qv_i=(b_i/b_{i-1})v_i,\qquad
 xv_i=u_i v_i+w_i v_{i+1},
 \qquad u_i=(1-b_i/b_{i-1})^{-1},
\]
where each \(w_i\ne0\) and \(\prod_i w_i=w\). In particular there exist noncommuting simple representations in every dimension \(d\geq2\), with nonscalar \(q\) for generic parameters.
\end{theorem}
\begin{proof}
Because \(q\) commutes with the simple-spectrum operator \(B\), both are diagonal in an eigenbasis of \(B\). Write \(qv_i=c_i v_i\), where \(c_i\ne0\), and \(xv_j=\sum_i x_{ij}v_i\). The equation \(BxB^{-1}=1+qx\) becomes
\[
 (b_i/b_j-c_i)x_{ij}=\delta_{ij}.
\]
Consequently \(c_i\ne1\), \(x_{ii}=(1-c_i)^{-1}\), and for each row \(i\) at most one off-diagonal entry can be nonzero, since the eigenvalues \(b_j\) are distinct.

Give the indices a directed graph with an arrow \(j\to i\) for every nonzero off-diagonal entry \(x_{ij}\). Every subspace invariant under \(B\) is a sum of eigenlines (by polynomial spectral projections); such a subspace is invariant under \(x\) precisely when its index set is closed under outgoing arrows. It is then invariant under \(q\) and all required inverses as well, since these operators are invertible and the subspace is finite-dimensional. Hence simplicity is equivalent to strong connectivity of this directed graph. For \(d\geq2\), a strongly connected graph with at most one incoming edge at every vertex is one directed cycle: each vertex must have at least one incoming and one outgoing edge, and the total number of edges is at most \(d\). Thus after cyclic indexing the nonzero off-diagonal entries are exactly \(x_{i+1,i}=w_i\), forcing \(c_i=b_i/b_{i-1}\).

For such a cycle matrix, the only determinant terms are the diagonal and the full cycle, so
\[
 \det x=\prod_i u_i+(-1)^{d-1}\prod_i w_i .
\]
Moreover \(1-u_i=-c_i u_i\) and \(\prod_i c_i=1\), giving
\[
 \det(1-x)=(-1)^d\det x.
\]
The two required units exist exactly under the stated exclusion of \(w\). Conversely, these parameters give invertible \(B,q,x,1-x\) with the required conjugation equations, so yield a representation. The directed cycle guarantees simplicity.

Finally an isomorphism must match eigenlines of \(B\) with the same eigenvalue, preserve the directed cycle and preserve its diagonal coefficients. Rescaling the eigenvectors changes the individual cycle weights by successive ratios, preserving their product; conversely any two nonzero weight lists with the same product can be matched by successive rescalings around the cycle. This proves the claimed parametrization. The excluded value and zero leave available choices of \(w\) over \(k\). Distinct eigenvalues and nonzero off-diagonal entries ensure that \(A=x^{-1}\) and \(B\) do not commute. Generic distinct \(b_i\) do not have all consecutive ratios equal, so \(q\) need not be scalar.
\end{proof}

This theorem concerns the simple-spectrum stratum only; it does not assert a classification when \(B\) has repeated eigenvalues or nontrivial Jordan blocks. The proof is an elementary matrix argument and is characteristic-independent.

\subsection{Faithful series model and structural consequences}

We now take \(k\) to be any field of characteristic zero. Inverting arbitrary nonzero elements of a noncommutative domain need not give a domain (see \cite[Section 7.11]{CohnFIR}). The following proof uses the specific atoms inverted in the coefficient ring \(R\) of Theorem~\ref{thm:skewlaurent}, not a general assertion that every universal localization embeds in a skew field.

\begin{lemma}\label{thm:series-coeff}
The substitution
\[
 q\longmapsto 1+u,\qquad x\longmapsto \tfrac12+v
\]
embeds \(R\) in the free formal power series algebra \(k\langle\!\langle u,v\rangle\!\rangle\).
\end{lemma}
\begin{proof}
Put \(P=k\langle q,x\rangle\). By the universal property of adjoining inverses, \(R\) is the universal localization of \(P\) at the following \(1\times1\) matrices (elements):
\[
 q,\quad x,\quad
 p_n=q^n x+\sum_{j=0}^{n-1}q^j\ (n\ge1),\qquad
 p_{-m}=x-\sum_{j=0}^{m-1}q^j\ (m\ge1).
\]
Indeed \(x_n=p_n\) for \(n>0\), while \(x_{-m}=q^{-m}p_{-m}\). Inverting \(q\) and these elements is precisely the original universal requirement.

All displayed elements are atoms of \(P\), meaning nonzero nonunits with no factorization into two nonunits. The elements \(q,x\) are atoms by total degree. For each of the others, grade \(P\) by the number of occurrences of \(x\). The maximal \(x\)-degree is additive on nonzero products because the product of the top homogeneous components is nonzero in the free algebra. Each \(p_n\) has \(x\)-degree one, so in any factorization one factor lies in \(k[q]\). The homogeneous component of \(x\)-degree one is identified with \(k[q]\otimes_k k[q]\) by \(q^i xq^j\leftrightarrow q^i\otimes q^j\). For positive \(n\), a left factor in \(k[q]\) would have to divide both \(q^n\) (by the degree-one component \(q^n\otimes1\)) and \(\sum_{j=0}^{n-1}q^j\) (by the degree-zero component). Their greatest common divisor is one. A right factor in \(k[q]\) would divide \(1\) in the right tensor coordinate, hence be a unit. For negative indices the degree-one component is \(1\otimes1\), so either kind of factor in \(k[q]\) is a unit. This proves atomicity.

Let \(\Sigma\) consist of these \(1\times1\) matrices and let \(\Sigma^*\) be its upper-triangular multiplicative closure as in Cohn \cite[Lemma 7.11.1]{CohnFIR}: its elements are invertible-row-and-column transforms of upper triangular matrices with the specified entries or \(1\) on the diagonal. Its localization is still \(R\), since a triangular matrix with invertible diagonal entries is invertible. Atomicity gives the factor-inverting property for the original singleton matrices: any square factorization of one of them has a unit factor in \(P\), and both factors become units in \(R\). Since \(P\) is a free ideal ring, the cited lemma implies that \(\Sigma^*\) is factor-inverting.

The affine substitution identifies \(P\) with \(k\langle u,v\rangle\). Its inclusion into \(k\langle\!\langle u,v\rangle\!\rangle\) is honest, in the sense that full square matrices remain full, by Cohn's inertia theorem \cite[Theorem 2.9.16]{CohnFIR}. To see the implication, a factorization of a polynomial matrix through \(r\) columns over the power series ring can, by total inertia, be transformed by an invertible \(r\times r\) matrix so that each product in the corresponding outer-product sum has both factors polynomial or is zero. Discarding zero outer products gives a factorization through at most \(r\) columns over the polynomial algebra. Thus a full polynomial matrix cannot become nonfull.

At \(u=v=0\) the elements \(q,x,p_n,p_{-m}\) have constant terms \(1,\tfrac12,n+\tfrac12,\tfrac12-m\), all nonzero. Therefore they are units in the power series ring, which also inverts \(\Sigma^*\). Cohn's injectivity criterion \cite[Proposition 7.5.9(ii)]{CohnFIR} for a factor-inverting multiplicative set and an honest inverting map now proves that the induced map from the universal localization \(R\) to the series ring is injective.
\end{proof}

\begin{theorem}\label{thm:center-domain}
For every field \(k\) of characteristic zero the algebra \(\mathcal F_k\) is a domain, its center is exactly \(k\), and it is neither left nor right Noetherian. If \(k\) is a computable field, the word problem in the specified finite presentation of \(\mathcal F_k\) is decidable.
\end{theorem}
\begin{proof}
The free power series algebra is a domain: the product of the lowest nonzero homogeneous components of two series is nonzero in the free polynomial algebra. Thus \(R\) is a domain by Lemma~\ref{thm:series-coeff}. In a skew Laurent ring with an automorphism and domain coefficients, the top-degree coefficient of the product of two nonzero Laurent sums is \(r_i\sigma^i(s_j)\ne0\), so \(\mathcal F_k\) is a domain.

Let \(z=\sum_i r_iB^i\) be central. Since \(\sigma(q)=q\), commuting with \(q\) forces each \(r_i\) to commute with \(q\). In the faithful series model, each \(r_i\) is therefore a series \(f_i(u)\) in \(u\) alone. Here the elementary centralizer fact follows by comparing homogeneous components: a polynomial commuting with \(u\) has no monomial involving \(v\), since the equation \(uh=hu\) forces all its nonzero words to start with \(u\), and repeated cancellation gives the assertion degree by degree.

Commuting with \(x\) gives \(r_i\sigma^i(x)=xr_i\) for every \(i\). Write \(q=1+u,\ x=\frac12+v\) and \(\sigma^i(x)=q^ix+s_i(q)\). The part of \(v\)-degree one reads
\[
 f_i(u)(1+u)^i v=v f_i(u).
\]
Comparing coefficients of \(vu^j\) for \(j>0\) forces \(f_i(u)\) to be constant. If that constant is nonzero, the same equation gives \((1+u)^i=1\), so \(i=0\) (its linear coefficient is \(i\), nonzero in characteristic zero for \(i\ne0\)). Consequently \(z\in k\), and the reverse inclusion is automatic.

For non-Noetherianity put \(u=q-1,\ v=x-\tfrac12\) in \(R\). The words \(u^nv\) for \(n\ge0\) are prefix-free: none is a prefix of another. Hence they are right-linearly independent over the whole free series algebra: the supports of series with these distinct prefixes are disjoint. They are therefore right-linearly independent over \(R\). Comparing Laurent coefficients gives right-linear independence over \(\mathcal F_k\) as well. The right ideals \(\sum_{n=0}^N u^nv\mathcal F_k\) form a strictly increasing chain. Similarly the suffix-free words \(vu^n\) are left-linearly independent over \(R\). If a finite sum \(\sum_n f_nvu^n=0\) holds in the skew Laurent algebra, its coefficient at \(B^i\) is \(\sum_n r_{n,i}\sigma^i(vu^n)=0\). Applying \(\sigma^{-i}\) and using this independence gives \(r_{n,i}=0\) for all \(n,i\). This yields a strictly increasing chain of left ideals too.

For decidability, the original finite presentation can be written with separate inverse generators for \(A,B,A-1\), and finitely many polynomial relations including the two-sided inverse equations. Over a computable field, equality to zero is semidecidable by enumerating finite polynomial combinations of the defining relations in the free algebra. Inequality to zero is semidecidable by first computing the finite Laurent sum using the explicit skew presentation, then successively computing all coefficients up to increasing word length in the series images of the \(r_i\). All required inverses have computable series coefficients, since their constant terms are nonzero. By faithfulness and Laurent uniqueness, a nonzero expression eventually exhibits a nonzero coefficient. Running the two procedures in parallel terminates on every input, and decides equality of arbitrary terms by taking their difference. No complexity bound is asserted.
\end{proof}

\subsection{Residual finite-dimensionality}

\begin{theorem}\label{thm:rfd}
For every field \(k\) of characteristic zero, the intersection of the kernels of all finite-dimensional \(k\)-linear representations of \(\mathcal F_k\) is zero.
\end{theorem}
\begin{proof}
We first work over an algebraically closed field \(k\). Let \(0\ne f=\sum_i r_iB^i\) and choose \(r_{i_0}\ne0\). By Lemma~\ref{thm:series-coeff}, one of its series coefficients is nonzero. Truncating the free series algebra at a degree beyond this coefficient gives a finite-dimensional algebra. Left multiplication on this algebra is a faithful matrix representation of the truncation; the matrices \(q=1+u,x=\frac12+v\) satisfy every coefficient-ring invertibility condition, and the image of \(r_{i_0}\) is nonzero.

Fix the resulting matrix size \(d\), and view a chosen nonzero entry of \(r_{i_0}(Q,X)\) as a rational function of the \(2d^2\) commuting entries of the matrices \(Q,X\). This use of matrix evaluation belongs to the standard theory of noncommutative rational functions and realizations \cite{KVV12,Volcic18}. We use only the elementary finite-expression part of that theory, not an assertion that all universal localizations are faithful in the free skew field. This is legitimate because every expression for \(r_{i_0}\) uses only finitely many of the specified inverses, which can be written using matrix adjugates and determinants. At the truncation point its denominators are nonzero and its value is nonzero. Thus, after clearing denominators, there is a nonempty Zariski-open condition on \((Q,X)\) ensuring that this evaluation is defined and nonzero.

Matrices \(Q\) with distinct root-of-unity eigenvalues, none equal to \(1\), are Zariski dense in \(M_d(k)\): tuples of roots of unity excluding \(1\) and repeated coordinates are dense in the diagonal torus, since a polynomial vanishing on all such tuples is zero by successive univariate specialization. Conjugation of diagonal matrices with distinct eigenvalues covers the dense simple-spectrum invertible stratum, yielding the assertion. Consequently we may choose such a \(Q\) for which the preceding open condition is nonempty as a condition on \(X\). Explicitly, a nonzero polynomial in the entries of \(Q,X\) defining a principal open subset of that condition has some nonzero coefficient as a polynomial in the \(X\)-entries; choose \(Q\) where that coefficient is nonzero.

For this \(Q\) choose a positive integer \(N\) divisible by its finite order and larger than the difference of the largest and smallest Laurent exponents of \(f\). Then \(Q^N=I\) and \(\sum_{j=0}^{N-1}Q^j=0\), since \(I-Q\) is invertible. Thus \(N\) is a common return time for \(X\mapsto I+QX\), all that is needed here. Individual orbits may be shorter: \((I-Q)^{-1}\) is fixed. For each \(0\le j<N\), invertibility of \(Q^jX+s_j(Q)\) is a nonempty principal open condition in \(X\), since \(Q^j\) is invertible and this affine map is surjective on \(M_d(k)\). The finite intersection of these conditions and the earlier nonvanishing condition is nonempty. Choose \(X\) in it. All required iterates, including negative ones, are now invertible by periodicity. We obtain a representation \(\pi:R\to M_d(k)\) with \(\pi(r_{i_0})\ne0\) and \(\pi\circ\sigma^N=\pi\), the latter equality following on generators and specified inverses.

On \(V=\bigoplus_{j\in\mathbb Z/N\mathbb Z} k^d\), represent \(r\in R\) by the block-diagonal matrix with block \(\pi(\sigma^j(r))\) on the \(j\)-th summand. Represent \(B\) by the cyclic shift carrying the \(j\)-th summand identically to the \((j-1)\)-st. Conjugation by this shift transforms the block for \(r\) into the block for \(\sigma(r)\), including at the cyclic seam by periodicity. This is a representation of the skew Laurent algebra. Apply \(f\) to a vector in summand \(i_0\) on which \(\pi(r_{i_0})\) is nonzero. Its output in summand \(0\) is precisely \(\pi(r_{i_0})\) on that vector: no other Laurent exponent contributes there because the exponent width is less than \(N\). Thus the representation does not annihilate \(f\).

For an arbitrary characteristic-zero field \(k\), extend scalars to its algebraic closure. The given finite presentation commutes with field extension, and the map \(\mathcal F_k\to\mathcal F_{\bar k}\) is injective by faithful flatness of a field extension. A separating finite matrix representation over \(\bar k\) uses only finitely many entries in the images of the finitely many original generators and their specified inverses, so it is defined over a finite algebraic extension of \(k\). Restriction of scalars gives a finite-dimensional \(k\)-representation still separating the original element.
\end{proof}

\paragraph{Scope.}
The above structural results concern the universal algebra with the unit conditions of Budden--Fenn over characteristic-zero fields. The localization and inertia criteria used in the proofs are classical results of Cohn, not new results about general localizations. The next step removes the characteristic assumption and replaces arbitrary finite-dimensional representations by simple ones.

\subsection{Extension to arbitrary characteristic and separation by simple modules}
We treat the base field and the field of definition of simple modules separately.

\begin{theorem}\label{thm:allchar}
For every field \(k\), the algebra \(\mathcal F_k\) is a domain, has center \(k\), is neither left nor right Noetherian, and is residually finite-dimensional. Its word problem is decidable if \(k\) is computable. If \(k\) is algebraically closed, the intersection of annihilators of its finite-dimensional simple modules is zero.
\end{theorem}
\begin{proof}
First suppose the field contains a scalar \(a\) outside its prime subfield in positive characteristic, or take \(a=1/2\) in characteristic zero. In either case \(a+j\ne0\) for every integer \(j\) interpreted in the field. The proof of Lemma~\ref{thm:series-coeff} works verbatim with \(q=1+u,\ x=a+v\): the atom argument is characteristic-free, and the denominator constant terms are \(1,a,a+n,a-m\), all nonzero. The three cited results of Cohn hold over an arbitrary commutative field. In the center calculation the same coefficient comparison gives \((1+u)^i=1\) whenever a nonzero constant Laurent coefficient has exponent \(i\). For any nonzero integer \(i\), this equality is impossible even in positive characteristic: for positive \(i\) the polynomial has degree \(i\) with leading coefficient \(1\), and for negative \(i\) invert the equality. The domain and non-Noetherianity arguments are unchanged with \(v=x-a\).

For a general base field one may extend to \(K=k(t)\), use \(a=t\), and apply the foregoing arguments there. Both \(R\) and \(\mathcal F_k\) commute with field extension by their presentations. The canonical maps to the extended algebras are injective, since they are the maps of vector spaces into their scalar extensions. The domain property descends. If an element is central in \(\mathcal F_k\), it commutes after extension with the generators and with \(K\), so its image is in \(K\); the intersection of \(\mathcal F_k\) with \(K\) in the scalar extension is \(k\) (extend the vector \(1\) to a basis). For non-Noetherianity over the original field choose the element \(xq-qx=vu-uv\). The words \(u^n(vu-uv)\) are right-linearly independent in the series ring: in a putative nontrivial finite relation, choose the smallest \(n\) with nonzero right coefficient, and examine the words beginning \(u^n v\). The term \(u^n v u\) times that coefficient is the only contributor to that prefix, and is nonzero. The analogous suffix argument shows that \((vu-uv)u^n\) are left-linearly independent. These families lie in \(R\) over \(k\), and the Laurent-coefficient argument of Theorem~\ref{thm:center-domain} transfers both independences to \(\mathcal F_k\). Thus the strictly increasing chains of one-sided ideals exist over \(k\) itself. The effective equality algorithm works over the computable rational function field \(k(t)\), so applies to inputs over any computable \(k\).

For separation by simple modules, now let \(k\) be algebraically closed, of arbitrary characteristic. It contains a suitable \(a\). Repeat the truncation and rational-function argument in Theorem~\ref{thm:rfd}. The roots of unity of order prime to the characteristic form an infinite set (all roots of unity can be used in characteristic zero); deleting finitely many of them leaves an infinite set, and the same diagonal specialization argument gives Zariski density. We may choose \(Q\) with distinct root-of-unity eigenvalues, none \(1\), and with order \(N\) greater than the Laurent exponent width of the given nonzero \(f\): require each eigenvalue to have order exceeding that width, which only deletes finitely many roots. The original nonvanishing condition on \(X\) remains nonempty for this \(Q\), as in Theorem~\ref{thm:rfd}. The affine transformation \(X\mapsto I+QX\) itself has order \(N\): its \(N\)-th iterate is the identity by invertibility of \(I-Q\), and its linear part has order \(N\). We now choose a point of full orbit length.

There are two additional open conditions on \(X\). In an eigenbasis of \(Q\), require every off-diagonal entry of \(X\) to be nonzero. Then the matrices \(Q,Q^j X+s_j(Q)\) act irreducibly for every \(j\): a \(Q\)-invariant subspace is a sum of eigenlines, and every proper nonempty set of eigenlines has a nonzero outgoing matrix entry. Next require the \(N\) traces \(\operatorname{tr}(Q^j X+s_j(Q))\), \(0\le j<N\), to be pairwise distinct. This forces the selected \(X\) to have exact period \(N\). Each equality of two such traces is a proper affine hyperplane, because \(Q^j-Q^\ell\ne0\) for distinct indices and the trace pairing on matrices is nondegenerate. The finitely many open conditions, together with all denominator conditions and nonvanishing of the selected coefficient, have nonempty intersection over the infinite field \(k\).

The resulting cyclic block representation used in Theorem~\ref{thm:rfd} still separates \(f\). Its restriction to \(R\) is a direct sum of pairwise nonisomorphic simple modules, by irreducibility and their distinct traces of \(x\). Every submodule of this multiplicity-free semisimple module is a sum of a subset of the summands (use the projections and the absence of nonzero homomorphisms between distinct simples). The operator \(B\) cyclically permutes the summands. Therefore no proper nonzero \(R\)-submodule is invariant under \(B\) and the representation of \(\mathcal F_k\) is simple. This proves separation by finite-dimensional simple representations. For arbitrary \(k\), extend to its algebraic closure, choose a separating representation, and restrict scalars from the finite algebraic extension generated by its finitely many matrix entries, as in Theorem~\ref{thm:rfd}. This proves residual finite-dimensionality over \(k\).
\end{proof}

\begin{corollary}\label{thm:allfield-simple}
Over every field \(k\), not necessarily algebraically closed, the intersection of annihilators of finite-dimensional simple \(\mathcal F_k\)-modules is zero. In particular its Jacobson radical is zero.
\end{corollary}
\begin{proof}
For \(0\ne f\in\mathcal F_k\), Theorem~\ref{thm:allchar} gives a finite-dimensional simple representation over \(\bar k\) which does not annihilate \(f\). The images of the finitely many original generators and their specified inverses have entries in a finite algebraic extension \(L/k\). Let \(C\subseteq M_d(L)\) be the image of \(\mathcal F_k\) under this representation restricted to \(k\). Then \(C\) is a finite-dimensional \(k\)-algebra, and its \(\bar k\)-linear span acts irreducibly on \(\bar k^d\), because that span is the image of \(\mathcal F_{\bar k}\). The radical \(J(C)\) is nilpotent. The subspace \(J(C)\bar k^d\) (the \(\bar k\)-span of all images under elements of \(J(C)\)) is invariant under \(C\) and its scalar span. If it were nonzero, irreducibility would give \(J(C)\bar k^d=\bar k^d\), and iteration would contradict nilpotence. Therefore \(J(C)\) acts by zero, and since \(C\) is a concrete matrix algebra this implies \(J(C)=0\). The finite-dimensional algebra \(C\) is semisimple, so its regular module is a finite direct sum of simple \(C\)-modules. Its nonzero element given by the image of \(f\) acts nontrivially on at least one such summand (otherwise it would act trivially on the regular module). Pulling back that simple module along the surjective map \(\mathcal F_k\to C\) yields the desired finite-dimensional simple \(k\)-module. No absolute simplicity of the descended module is asserted.
\end{proof}
No assertion that all finite-dimensional representations are semisimple, or that all simple modules have finite dimension, is made.
\section{Problem 28A: an explicit free biquandle}
The first question of Problem 28 in \cite{FIKM} asks for a descriptive representation of the free biquandle. By the collapse theorem, it suffices to construct the free object in the strong switch convention: the very same universal property then holds in the original weak category. We give the construction and proof in full, rather than invoking an abstract term quotient. For every nonempty generator set \(X\) it produces a freely completed permutation table \(S_X\) and a biquandle on the conjugates of the basis of \(F(S_X)\). The notation \(\FB(X)\) refers to the free biquandle and \(\FQ(S)\) to the free right quandle.

\subsection{Conventions and a characterization of biquandles}
A \emph{right quandle} is a set with an operation $a*b$ such that $a*a=a$, every $R_b:a\mapsto a*b$ is a bijection, and $(a*b)*c=(a*c)*(b*c)$. We write $a*^{-1}b=R_b^{-1}(a)$. Composition of maps is right to left. Thus \(R_b\) is a right quandle translation, whereas \(L_a\) below acts on the second input of the switch with first input \(a\) fixed.

In the notation of Fenn, Jordan-Santana and Kauffman, a strong biquandle has a bijective switch $r(a,b)=(b_a,a^b)$ satisfying the braid equation $r_{12}r_{23}r_{12}=r_{23}r_{12}r_{23}$ on triples. The down map $b\mapsto b_a$ for fixed $a$ and the up map $a\mapsto a^b$ for fixed $b$ are bijections. The type-I condition is that the fixed pairs of $r$ have both coordinate projections bijective: for each value of either coordinate there is exactly one fixed pair with that coordinate. These are the strong birack and biquandle conditions of \cite[\S4]{FJK}. Morphisms are functions commuting with $r$ (and hence with its inverse and all uniquely determined division and type-I operations). Here $r_{ij}$ acts on adjacent coordinates and leaves the remaining coordinate unchanged.

We recall the biquandle-structure description from \cite[Remark~2.8 and Theorem~4.5]{bns22}, including the conversion of conventions.
\begin{lemma}[Quandle description]\label{free:characterization}
Equivalently, a strong biquandle is a right quandle $Q$ with a family of automorphisms $\beta_b\in\Aut(Q)$ satisfying
\begin{equation}\label{free:bns}
\beta_{\beta_b(a*b)}\beta_b=\beta_{\beta_a(b)}\beta_a,
\qquad D(b)=\beta_b(b)\text{ is bijective}.
\end{equation}
Put $L_b=\beta_b^{-1}$. The switch is
\begin{equation}\label{free:switch}
r(a,b)=(u,v),\qquad u=L_a(b),\quad v=L_u^{-1}(a*u).
\end{equation}
In the BNS convention \cite[Remark~2.8]{bns22} and \cite[Theorem~4.5]{bns22}, the two operations are $a\mathbin{\overline{*}}b=\beta_b(a)$ and $a\mathbin{\underline{*}}b=\beta_b(a*b)$. Thus $b_a=L_a(b)$ and $a^b=\beta_{b_a}(a*(b_a))$ in the original switch notation. Morphisms in these descriptions agree.
\end{lemma}
\begin{proof}
\emph{From the switch to the quandle.} Starting with a strong switch, define $L_a(b)=b_a$ and define $a*u=L_u(v)$ when $r(a,L_a^{-1}(u))=(u,v)$. Each $R_u$ is bijective because $r$ is bijective and the input $L_a^{-1}(u)$ is uniquely determined by $a,u$. Fixed pairs are exactly $(a,L_a^{-1}(a))$, by the type-I condition and left nondegeneracy. Hence $a*a=a$ and $D(a)=L_a^{-1}(a)$ is bijective.

\emph{Equivariance and the braid identity.} Comparing the first coordinates of the two braid composites on $(p,b,c)$, for arbitrary $c$, gives
\begin{equation}\label{free:Lid}
L_p L_b=L_u L_v,\qquad u=L_p(b),\quad v=L_u^{-1}(p*u).
\end{equation}
We show that every $L_a$ preserves $*$. Write $r(a,b)=(u,v)$, $r(b,c)=(m,n)$, and $r(a,m)=(p,k)$. In the left braid composite the first two steps send $(a,b,c)$ to $(u,L_v(c),\ldots)$. The first coordinate of the last step is $L_uL_v(c)=L_aL_b(c)=p$ by \eqref{free:Lid}; its second coordinate is therefore $L_p^{-1}(u*p)$ by \eqref{free:switch}. In the right composite the first two steps send $(a,b,c)$ to $(p,k,n)$. The last step has second coordinate $L_k(n)$. Equality of these second coordinates gives $u*p=L_pL_k(n)$. Applying \eqref{free:Lid} to $r(a,m)=(p,k)$ gives $L_pL_k=L_aL_m$, while $L_m(n)=b*m$. Hence
\[
u*p=L_p L_k(n)=L_a(b*m).
\]
Substitute $u=L_a(b)$ and $p=L_a(m)$. Since $m=L_b(c)$ ranges over the entire set as $c$ varies, the resulting identity shows that $L_a$ preserves $*$.

For either direction of the lemma, the bijection
\[
J(a,b,c)=(a,L_a(b),L_aL_b(c))
\]
conjugates $r_{12},r_{23}$ to the adjacent maps of the form $r_Q(x,y)=(y,x*y)$, respectively. Indeed for $r_{12}$ this follows from $L_u(v)=a*u$ and $L_uL_v=L_aL_b$; for $r_{23}$, write $r(b,c)=(m,n)$ and use $L_aL_m(n)=L_a(b*m)=L_a(b)*L_a(m)$. The braid equation for $r_Q$ is precisely right self-distributivity. This proves the quandle axioms starting from the switch. Inverting \eqref{free:Lid} and replacing $b$ by $L_p^{-1}(u)$ yields \eqref{free:bns}.

\emph{From the quandle to the switch.} Conversely, start with a quandle and \eqref{free:bns}, define $r$ by \eqref{free:switch}, and obtain \eqref{free:Lid} by inversion. The map $r$ is bijective: given $(u,v)$, recover $a=R_u^{-1}\bigl(L_u(v)\bigr)$, then $b=L_a^{-1}(u)$. The identity for $J$ gives the braid equation. Left nondegeneracy follows from $L_a$ being bijective. For right nondegeneracy consider the auxiliary map $P(a,u)=(\beta_a(u),\beta_u(a*u))$. If $P(a,u)=(b,v)$, then \eqref{free:bns} gives $\beta_v\beta_u=\beta_b\beta_a$, and evaluation at $u$ gives $\beta_v(D(u))=D(b)$. Consequently
\[
u=D^{-1}(\beta_v^{-1}(D(b))),\qquad
 a=R_u^{-1}(\beta_u^{-1}(v)).
\]
Conversely, for these $u,a$, the second output of $P$ is $v$; if the first output is $b'$, the same identity gives $D(b')=D(b)$, hence $b'=b$. Thus $P$ is bijective. Since $r(a,b)=(u,v)$ exactly when $P(a,u)=(b,v)$, for fixed $b$ every $v$ has a unique preimage $a$, as required. The inverse switch is also nondegenerate: for fixed $u$, its first output $a=R_u^{-1}\bigl(L_u(v)\bigr)$ varies bijectively with $v$. For fixed $v$, its second output $b$ varies bijectively with $u$, by the bijectivity of $P$ and the unique formula for $a$ given $u,v$. Finally, \eqref{free:switch} and $a*a=a$ show that the fixed pairs are exactly $(a,D(a))$; both projections are bijective.

\emph{Morphisms and conventions.} The formulas $L_a(b)=b_a$ and $a*u=L_u(v)$ with $r(a,L_a^{-1}(u))=(u,v)$ recover the quandle and structure maps from $r$. Their inverses and $D^{-1}$ are preserved by any morphism by uniqueness of preimages. Conversely, a quandle morphism $q$ with $qL_a=L_{q(a)}q$ preserves the switch by \eqref{free:switch}. Explicitly, $r(a,\beta_a(u))=(u,\beta_u(a*u))$. Thus the BNS upper operation on $(u,a)$ is the second input $\beta_a(u)$ in this identity, and the lower operation on $(a,u)$ is the second output $\beta_u(a*u)$. The same morphisms preserve these operations and their inverses.
\end{proof}

\subsection{A freely completed permutation table}
A table is a set $S$ with bijections $L_s:S\to S$ for all $s\in S$ such that $D(s)=L_s^{-1}(s)$ is bijective. Morphisms preserve the operations $L_s(t),L_s^{-1}(t),D^{-1}(t)$.
\begin{lemma}\label{free:table}
Every nonempty set $X$ admits an explicit free table $S=S_X$. If $X$ is finite, the symbols of $S$ and its three operations can be effectively enumerated or evaluated.
\end{lemma}
\begin{proof}
Start with the symbols $X$ and no entries of a partial table $T$. Maintain injectivity of each partial row and require the entries $T(s,t)=s$ to form a partial matching between rows and columns. At each stage, use a snapshot of the existing symbols, and carry out the following three phases in order, skipping already satisfied requests:
\begin{enumerate}
\item For each undefined $T(s,t)$ on snapshot symbols, introduce a fresh output $u$ and set $T(s,t)=u$.
\item For each snapshot pair $(s,u)$ with $u$ missing from the image of row $s$, introduce a fresh input $t$ and set $T(s,t)=u$.
\item For each snapshot $t$ with no diagonal witness, introduce a fresh row symbol $s$ and set $T(s,t)=s$.
\end{enumerate}
All fresh symbols are distinct. Phase 1 uses a new output and adds no diagonal witness. Phase 2 uses a new input and a previously unused row output. Phase 3 creates a new row at an unmatched column. Hence the two invariants persist. In the union over stages, all requests are eventually met: each row is a permutation and the diagonal witnesses form a bijective matching. For infinite $X$, use disjoint tagged sets of fresh symbols in each phase.

For example, if $X=\{x\}$, the first stage introduces three distinct symbols $a,b,c$ with
\[
L_x(x)=a,\qquad L_x(b)=x,\qquad L_c(x)=c.
\]
Thus $D(x)=b$ and $D^{-1}(x)=c$. In the switch notation the latter two symbols correspond to the two possible type-I partners of $x$, according to which coordinate is prescribed. Subsequent stages apply the same three rules to all previously introduced symbols.

Any map $X\to C$ to a table extends uniquely, since the image of each new symbol is forced, respectively, by $L_s(t)$, $L_s^{-1}(u)$ or $D^{-1}(t)$ in $C$. Induction on the stage and phase proves preservation of every entry. No injectivity of the map into $C$ is required. For finite $X$, each stage is finite; a fixed ordering gives an effective numbering, and searching successive stages evaluates all three operations.
\end{proof}

\subsection{The free quandle as conjugates}
We use the standard free-quandle model and recall the proof to fix the direction of conjugation.
\begin{lemma}\label{free:freeq}
For any nonempty set $S$, the conjugates $w^{-1}sw$ of its free generators in $H=F(S)$ form the free right quandle on $S$, under $a*b=b^{-1}ab$.
\end{lemma}
\begin{proof}
Conjugation satisfies the three quandle axioms directly. For any function $f:S\to Q$ into a right quandle, let $H$ act on the right of $Q$ by letting each generator $s$ act as $R_{f(s)}$ (and its inverse as $R_{f(s)}^{-1}$). Write the action as $y\cdot w$. Define
\[
q(w^{-1}sw)=f(s)\cdot w.
\]
If $w^{-1}sw=v^{-1}tv$, abelianization of $H$ gives $s=t$, and $vw^{-1}$ centralizes $s$. By the reduced-word normal form in a free group, the centralizer of $s$ is $\langle s\rangle$. Indeed, write a reduced word as $s^k z$, where $z$ is empty or begins with a letter other than $s^{\pm1}$. If $z$ is nonempty, $z^{-1}sz$ is reduced and has length $2|z|+1>1$, so the word cannot centralize $s$. Thus $v=s^k w$ for some integer $k$, and $f(s)\cdot v=f(s)\cdot w$ by idempotence. This proves well-definedness.

Every right translation is a quandle automorphism, so for each $y,z\in Q$ and $v\in H$,
\[
(y\cdot v^{-1}*z)\cdot v=y*(z\cdot v).
\]
If $a=w^{-1}sw$ and $b=v^{-1}tv$, then
\[
\begin{aligned}
q(a*b)&=f(s)\cdot(wv^{-1}tv)\\
&=((q(a)\cdot v^{-1})*f(t))\cdot v\\
&=q(a)*(f(t)\cdot v)=q(a)*q(b).
\end{aligned}
\]
All conjugates are obtained by successive right translations or their inverses by elements of $S$. This forces uniqueness of $q$, proving the claim.
\end{proof}

\subsection{A bijective cocycle and the model}
For \(s\triangleright t=L_s(t)\), a table is exactly a diagonal left-regular magma in the sense of Al-Kaabi, Ebrahimi-Fard and Manchon \cite[Section~5.4]{post24}. A magma map automatically preserves inverse rows and the inverse diagonal by uniqueness of preimages. Their Theorem~12 extends the magma to the free post-group over it, and Proposition~14 identifies the two associated group laws by an isomorphism fixing the basis. We give a Cayley-tree implementation to make the cocycle and its inverse effective. We keep the two group multiplications distinct: juxtaposition denotes multiplication in $H$, and $\circ$ denotes a second group law defined below. Let $H=F(S)$ and let $G$ be a second copy of the free group on $S$. Define $\Lambda:G\to\Aut(H)$ by extending each basis permutation $L_s$ to $H$. The homomorphism $G\to H\rtimes_\Lambda G$ given by $s\mapsto(s,s)$ has first component $\pi$, the unique cocycle with
\[
\pi(s)=s,\qquad \pi(gh)=\pi(g)\Lambda_g(\pi(h)).
\]
\begin{lemma}\label{free:cocycle}
The cocycle $\pi:G\to H$ is bijective.
\end{lemma}
\begin{proof}
The oriented edges from $g$ to $gs$ and $gs^{-1}$ in the Cayley tree of $G$ map to edges at $\pi(g)$ labelled $\Lambda_g(s)$ and $\Lambda_g(D(s))^{-1}$, respectively, since $\pi(s^{-1})=D(s)^{-1}$. Both label maps are bijections onto the positive and negative labels. Thus the induced map of Cayley trees is locally bijective. The unique reduced path from $1$ to any vertex of $H$ lifts uniquely from $1$ in $G$. If two distinct vertices of the Cayley tree of $G$ had the same image, the reduced path joining them would map to a nonempty closed path in the Cayley tree of $H$. Local injectivity ensures that the image has no backtracking, contradicting the fact that a tree has no nonempty reduced closed path. This proves bijectivity.
\end{proof}
Transport the group law of $G$ to $H$ by $\pi$, writing
\[
a\circ b=a\lambda_a(b),\qquad \lambda_a=\Lambda_{\pi^{-1}(a)}.
\]
Since $\pi$ transports the multiplication, $\circ$ is a group law with identity $1$, and $\lambda_{a\circ b}=\lambda_a\lambda_b$. The action $\Lambda$ is generated by extensions of permutations of $S$, so its image lies in the embedded subgroup $\Sym(S)\leq\Aut(H)$. Thus $\lambda_a(S)=S$ for every $a\in H$, not only for $a\in S$. Also $\lambda_s|_S=L_s$ because $\pi(s)=s$. 

These two laws form a \emph{skew left brace}. Our convention writes its additive law by juxtaposition: both groups have identity \(1\), and
\[
 a\circ(bc)=(a\circ b)a^{-1}(a\circ c).
\]
Here this follows at once from \(a\circ b=a\lambda_a(b)\) and the fact that \(\lambda_a\) is an automorphism. Conversely the brace identity and the two group laws imply that \(\lambda_a(b)=a^{-1}(a\circ b)\) is an automorphism of the additive group and that \(\lambda_{a\circ b}=\lambda_a\lambda_b\). A brace morphism preserves both group laws.

\begin{theorem}\label{free:main}
Let $S=S_X$ be the table of \cref{free:table}. Set
\[
B=\{w^{-1}sw:s\in S,\ w\in H\},\qquad a*b=b^{-1}ab.
\]
With $\beta_b=\lambda_b^{-1}$ and operations
\[
a\mathbin{\overline{*}}b=\beta_b(a),\qquad
a\mathbin{\underline{*}}b=\beta_b(a*b),
\]
$B$ is the free strong biquandle on $X$.
\end{theorem}
\begin{proof}[Proof of the axioms]
The quandle $B$ is free on $S$ by \cref{free:freeq}. Every $\lambda_b$ and its inverse preserves $B$. The following identity holds:
\[
b\circ\beta_b(a*b)=ab=a\circ\beta_a(b).
\]
Applying $\lambda$ and taking inverses gives \eqref{free:bns}. In the ambient set $H$ the diagonal $a\mapsto\lambda_a^{-1}(a)$ equals $(a^{\circ-1})^{-1}$, where the unmarked inverse is taken in $H$. This follows from $a\circ a^{\circ-1}=a\lambda_a(a^{\circ-1})=1$. Its inverse is $a\mapsto(a^{-1})^{\circ-1}$. If $c=(a^{-1})^{\circ-1}$, then $c\circ a^{-1}=1$, so $\lambda_c(a)=c$, so $c\in B$ whenever $a\in B$. Thus both the diagonal and its inverse preserve $B$, and \eqref{free:bns} holds on $B$. \cref{free:characterization} then gives a strong biquandle in the original switch convention, with its explicit switch given by \eqref{free:switch}. Moreover the restrictions of $L_s=\lambda_s$ to $S$ recover the original table, including the diagonal and its inverse.
\end{proof}

\subsection{Universal property}
\begin{proof}[Completion of the proof of \cref{free:main}]
Let $C$ be an arbitrary strong biquandle with associated quandle $Q(C)$, and let $f:X\to C$ be any map. Its underlying table $(C,L,D)$ satisfies the hypotheses of \cref{free:table} by \eqref{free:bns}. Extend $f$ to a table morphism on $S$, then to a quandle morphism $q:B=\FQ(S)\to Q(C)$. We must show
\begin{equation}\label{free:eqv}
qL_a=L_{q(a)}q\qquad (a\in B).
\end{equation}
In $B$, write $L_a=\lambda_a|_B$. As shown above, each such automorphism preserves the set $S$ bijectively. For $a\in S$, \eqref{free:eqv} holds on $S$ by table freeness, hence on $B$ by quandle freeness. Whenever \eqref{free:eqv} holds, the corresponding identity for inverses holds as well, since both $L$ maps are bijective.

For $a\in B$ define its complexity by
\[
\ell(a)=\min\{|z|:a=z^{-1}sz,\ s\in S,\ z\in H\},
\]
where $|z|$ is reduced-word length. Every basis-permuting automorphism preserves $\ell$ (apply it and its inverse to shortest representatives). We prove \eqref{free:eqv} by strong induction on $\ell(w)$, with the case $\ell(w)=0$ established above. If $\ell(w)=n+1$, remove the last letter of a shortest conjugator to write $w=a*t$ or $w=a*^{-1}t$ for some $t\in S$ and $\ell(a)\leq n$. Here $*^{-1}$ denotes inverse right quandle translation.

\emph{Positive step.} Write $w=a*t$ and set
\[
u=D^{-1}(t),\qquad p=L_u(a),\qquad b=L_p^{-1}(u).
\]
Here $u,b\in S$ and $p$ has conjugator length no greater than that of $a$. Furthermore $L_p(b)=u$. Since $D(u)=t$ means $L_u(t)=u$, the quandle automorphism property gives
\[
p*u=L_u(a)*L_u(t)=L_u(a*t),\qquad L_u^{-1}(p*u)=w.
\] Equation~\eqref{free:Lid} gives $L_w=L_u^{-1}L_pL_b$. In $C$ the images of $u,p,b,w$ satisfy the same defining equalities, by the induction hypothesis and the fact that $q$ preserves $*$ and the table operations. Applying \eqref{free:Lid} in $C$ yields $L_{q(w)}=L_{q(u)}^{-1}L_{q(p)}L_{q(b)}$. Thus
\[
qL_w=qL_u^{-1}L_pL_b
      =L_{q(u)}^{-1}L_{q(p)}L_{q(b)}q=L_{q(w)}q.
\]

\emph{Negative step.} Write $w=a*^{-1}u$ with $u\in S$. Put $v=L_u^{-1}(a)$ and $b=L_w^{-1}(u)\in S$. Since $w*u=a$, \eqref{free:Lid} gives $L_wL_b=L_uL_v$. Because $L_b(D(b))=b$ and $L_w(b)=u$, evaluation at $D(b)$ yields
\[
u=L_uL_v(D(b)),\qquad b=D^{-1}\bigl(L_v^{-1}(D(u))\bigr).
\]
The element $v$ has conjugator length no greater than that of $a$. Crucially, we do not assume \eqref{free:eqv} for $w$ in the target. Define $b'=L_{q(w)}^{-1}(q(u))$ there. As $q(w)*q(u)=q(a)$ and $L_{q(u)}^{-1}(q(a))=q(v)$, the identity in $C$ reads $L_{q(w)}L_{b'}=L_{q(u)}L_{q(v)}$. Evaluating it at $D_C(b')$ gives $q(u)=L_{q(u)}L_{q(v)}(D_C(b'))$. Applying the inverses in order yields
\[
D_C(b')=L_{q(v)}^{-1}(D_C(q(u)))=q(D(b))=D_C(q(b)).
\]
The middle equality uses the induction hypothesis and the table morphism property, since $D(u),D(b)\in S$. Injectivity of $D_C$ implies $b'=q(b)$. Now $L_w=L_uL_vL_b^{-1}$ and $L_{q(w)}=L_{q(u)}L_{q(v)}L_{q(b)}^{-1}$, so
\[
qL_w=L_{q(u)}L_{q(v)}L_{q(b)}^{-1}q=L_{q(w)}q.
\]
This completes the induction.

Consequently $q$ preserves $\beta_b=L_b^{-1}$ as well as the quandle operation, so it preserves both biquandle operations. Any strong biquandle morphism extending $f$ must agree with the table extension on $S$. Since $S$ generates $B$ as a quandle, the morphism must then agree with $q$ on all of $B$. Thus the extension exists and is unique. This proves the universal property for every strong target, without assuming its injectivity into a brace or structure group.
\end{proof}

\subsection{Consequences and relation to prior work}
\begin{corollary}[The free-associated-quandle question]\label{free:associated}
For every nonempty set \(X\), the associated quandle of \(\FB(X)\) is isomorphic to \(\FQ(S_X)\). In particular the free biquandle is obtained from a biquandle structure on a free quandle, as anticipated by Bardakov--Nasybullov--Singh \cite[discussion after Proposition~4.24 in the preprint]{bns22}.
\end{corollary}
\begin{proof}
By Theorem~\ref{free:main}, the constructed model is the free biquandle. By Lemma~\ref{free:freeq}, its associated quandle consists of conjugates of basis elements, with the conjugation operation.
\end{proof}
\begin{corollary}\label{free:algorithm}
For finite nonempty \(X\), \(S_X\) is countably infinite and equality of biquandle terms is decidable.
\end{corollary}
\begin{proof} For finite nonempty $X$, each stage is finite. The first phase creates a fresh output symbol with an empty row; the next stage must fill that row and creates further fresh output symbols. Hence $S_X$ is countably infinite. \cref{free:cocycle} is effective: to lift a positive edge labelled $t$ from $\pi(g)$, append $s=\Lambda_g^{-1}(t)$ to $g$; for a negative edge labelled $t^{-1}$, append $s^{-1}$ with $s=D^{-1}(\Lambda_g^{-1}(t))$. Hence $\lambda_a$ and its inverse are computable on reduced words. The displayed quandle and switch operations are computable by these formulas and free reduction. The axioms proved above guarantee existence and uniqueness of the preimages defining the inverse switch, divisions with one input prescribed, and type-I operations. Since $B$ and $B^2$ are effectively enumerable, these preimages can be found by search using the computable forward operations. By structural induction on a term in the strong-biquandle signature, starting from its generators in $X$, every term therefore evaluates to a specific reduced word in $H$ belonging to $B$. Two terms are equal in $\FB(X)$ if and only if their reduced words agree, by the universal property just proved.
\end{proof}

\paragraph{A one-generator calculation.}
For \(X=\{x\}\), the first completion stage gives distinct basis letters \(x,a,b,c\) with \(L_x(x)=a,\ L_x(b)=x,\ L_c(x)=c\). Thus the fixed pairs with first coordinate \(x\) and second coordinate \(x\) are respectively \((x,b)\) and \((c,x)\); the switch fixes each of these pairs. The upper operation in the structure convention gives \(x\mathbin{\overline{*}}x=b\), whereas \(r(x,x)\) has first coordinate \(a\), so the latter pair is not fixed. Further, the associated quandle elements \(x*a=a^{-1}xa\) and \(x*^{-1}a=axa^{-1}\) are different from one another and from the four basis letters, by free reduction. This provides explicit distinct elements of the one-generator free biquandle, using operations recoverable from its switch rather than merely arbitrary extra symbols.

\paragraph{Relation to previous constructions.}
The associated quandle is free on \(S_X\), not merely on the original letters. This answers the question following Proposition~4.24 of \cite{bns22}. The universal-property proof above uses neither residual finiteness of arbitrary free skew braces nor an embedding of the target biquandle into its structure group.

\subsection{Comparison with free skew braces and free injective solutions}
The structure group and cocycle background originates in Lu--Yan--Zhu and Soloviev \cite{LuYanZhu,Soloviev}; the associated rack and injectivization are developed in \cite{LebedVendramin}. Jespers, Letourmy, Properzi, Trombetti and Van Antwerpen \cite[Theorems~3.7, 3.11 and Proposition~3.12 of v2]{JLP26} identify the structure skew brace of a free solution with the free skew brace, and describe the free injective solution inside that brace by additive conjugates of lambda-translates of the original generators. Thus the abstract description by conjugates in a brace is not new. We give an explicit comparison, keeping separate the two meanings of injectivity: injectivity of the switch as a map of pairs, and injectivity of the canonical map into its structure group.

\paragraph{Composing the free constructions.}
The brace assertion below follows by composing Lemma~\ref{free:table} with \cite[Theorem~12 and Proposition~14]{post24}. Indeed a skew left brace is equivalently a post-group, with
\(a\triangleright b=\lambda_a(b)\) and \(a\circ b=a(a\triangleright b)\). Every assignment of \(X\) into such a target first extends uniquely to a magma map on \(S_X\), then to a post-group morphism on \(F(S_X)\). The resulting object is free as a brace on \(X\); the common basis for the two groups is \(S_X\). We verify this identification directly for our cocycle, then compare the biquandle universal properties.

\begin{proposition}\label{free:bracecomparison}
The skew brace \(H\) used in Theorem~\ref{free:main} is free on \(X\) in the category of skew left braces. Both its group structures are free groups on the same table \(S_X\). Moreover the free biquandle \(B\) is the free injective non-degenerate bijective solution on \(X\), in the structure-group sense of injective.
\end{proposition}
\begin{proof}
For any skew left brace \(E\), with additive group written multiplicatively, its canonical solution is
\[
 r_E(a,b)=(u,v),\qquad u=\lambda^E_a(b),\quad v=(\lambda^E_u)^{-1}(u^{-1}au).
\]
Its associated quandle is conjugation. Its diagonal \(D_E(a)=(\lambda^E_a)^{-1}(a)=(a^{\circ-1})^{-1}\) is bijective, with inverse \(a\mapsto(a^{-1})^{\circ-1}\), by the same calculation as for \(H\). Thus the underlying lambda table of \(E\) satisfies Lemma~\ref{free:table}. Any assignment \(X\to E\) extends uniquely to a table map \(f:S\to E\). Extend it as a group map \(h:H\to(E,\cdot)\) and, separately, as a group map \(g:G\to(E,\circ)\). For each basis symbol \(s\) the identity \(h\Lambda_s=\lambda^E_{g(s)}h\) holds on \(S\) by the table property and therefore on the entire free group. It holds for inverse basis elements and products as well, since both lambda actions are group homomorphisms. The two maps \(h\pi\) and \(g\), regarded as maps into the underlying set of \(E\), agree on the identity and on the positive and negative basis elements (use the cocycle identity for inverses). Both obey
\[
 (h\pi)(ab)=(h\pi)(a)\lambda^E_{g(a)}((h\pi)(b)),\qquad
 g(ab)=g(a)\lambda^E_{g(a)}(g(b)).
\]
Induction on reduced words gives \(h\pi=g\), so \(h\) preserves the transported circle law. A brace morphism must preserve the table operations, including the inverse diagonal, and then the additive group map, proving uniqueness. This identifies the free brace on \(X\).

The implication from structure-group injectivity to the biquandle property is already used by Colazzo--Van Antwerpen \cite[Section~3, Definition~3.10 and Remark~3.11]{CVA26}, following \cite{LebedVendramin}. For completeness, for any injective solution \(Y\) in the structure-group sense, a pair with \(r(a,b)=(a,c)\) satisfies the relation \(g_Y(a)g_Y(b)=g_Y(a)g_Y(c)\) in its structure group, hence \(b=c\). Likewise if the second output equals the second input then the first output equals the first input. Local non-degeneracy now gives both fixed-pair projections onto, and uniqueness follows from local bijectivity. Thus every such solution is a biquandle. Conversely \(B\) itself is injective in the structure-group sense: its inclusion into \(H\) is a morphism to the canonical solution of the brace, so the map from its structure group to \((H,\circ)\) induced by the crossing relations sends the canonical generator indexed by \(b\in B\) to \(b\). Distinct elements of \(B\) remain distinct. The universal property of Theorem~\ref{free:main}, restricted to injective targets, now identifies it with the free injective solution of \cite[Theorem~3.11]{JLP26}.
\end{proof}
In fact the table basis admits a direct description:
\[
 S_X=\bigcup_{b\in H}\lambda_b(X).
\]
Every \(\lambda_b\) permutes \(S_X\). For the reverse inclusion, each new symbol of phase~1 or~2 is obtained by a row or inverse row, and so is in the orbit of an earlier symbol. A new row \(s=D^{-1}(t)\) of phase~3 satisfies \(\lambda_s(t)=s\), so it too lies in the orbit of \(t\). This proves the formula by induction. Taking additive conjugates recovers precisely \cite[Proposition~3.12]{JLP26} in the unrestricted injective category. The additional content of Theorem~\ref{free:main} is that the same explicit model works for maps into \emph{all} biquandles: a target need not embed into its structure group.

\paragraph{Why the unrestricted free solution is different.}
The canonical map to the injectivization factors through the associated biquandle \cite[Definition~3.10 and Remark~3.11]{CVA26}. Question~3.9 of \cite[v2]{JLP26} asks about the free solution itself. Theorem~5.9 and Corollary~5.10 there prove noninjectivity for a particular equational class attached to right nilpotency of class at most two. Noninjectivity of that quotient alone would not prove the unrestricted case. Instead, use the inverse of their two-point permutation solution \((a,b)\mapsto(b+1,a)\). In fact, for the unrestricted free non-degenerate bijective solution on a nonempty set, the canonical structure-group map cannot be injective. For a generator \(x\), let \(y=\lambda_x^{-1}(x)\), and let \(z=\rho_y(x)\), so that \(r(x,y)=(x,z)\). The structure-group relation gives \(g(x)g(y)=g(x)g(z)\), hence \(g(y)=g(z)\). In the two-element solution
\[
 r(a,b)=(b,a+1)\quad(a,b\in\mathbb Z/2\mathbb Z),
\]
the two braid composites both send \((a,b,c)\) to \((c,b+1,a)\), and the translations and switch are bijective. Assigning \(x\) to \(0\) in this solution sends \(y\) to \(0\) and \(z\) to \(1\), so \(y\ne z\) in the unrestricted free solution. Thus the same witness, with the switch inverted and the two terms specified before passing to the group, gives a negative answer in the unrestricted category. This is a short consequence of the earlier ideas, not a statement about all equational subclasses.

\subsection{Finite separating targets}
The preceding explicit construction also permits finite approximations. The following argument concerns free objects, not arbitrary finitely generated skew braces or arbitrary biquandles.

\begin{lemma}\label{free:finitetable}
Every finite partial table satisfying row injectivity and the partial diagonal-matching invariant of Lemma~\ref{free:table} extends to a total diagonal table of size at most \(2|U|\), where \(U\) is its finite carrier. All original symbols remain distinct.
\end{lemma}
\begin{proof}
Take its finite carrier \(U\), including all entries and outputs. Add one fresh symbol for every old row missing its own output. In each such row prescribe its own output at a distinct fresh column. All old rows now have exactly one prescribed diagonal witness; these witnesses use distinct columns. The number of unused columns of the enlarged carrier equals the number of new rows. Assign them bijectively to the new rows as their diagonal witnesses, and prescribe the corresponding own outputs. Each row is now a partial injection containing its own output, and the diagonal matching is complete. Independently extend each partial row to a permutation by matching unused inputs to unused outputs. This does not change the diagonal witnesses. At most one symbol was added per original row. No injectivity down the columns is required.
\end{proof}

\begin{lemma}\label{free:finitequotient}
For any finite nonempty diagonal table \(T\), the brace obtained by the cocycle construction on \(F(T)\) is residually finite as a brace.
\end{lemma}
\begin{proof}
Use the same notation \(G,H,\pi,\Lambda\) as in the construction, with \(T\) in place of \(S\). The subgroup \(K=\ker(\Lambda:G\to\operatorname{Sym}(T))\) has finite index in \(G\). Its image \(J=\pi(K)\) is an additive subgroup of \(H\): on \(K\) the cocycle is a homomorphism, and \(\pi\) is a bijection. For \(k\in K\) and \(g\in G\), \(\pi(kg)=\pi(k)\pi(g)\); consequently \(\pi\) maps the right cosets \(Kg\) bijectively to the cosets \(J\pi(g)\), and \(J\) has finite index in \(H\). Every element of \(J\) has trivial lambda action.

Given \(1\ne w\in H\), residual finiteness of the finitely generated free group gives a finite-index subgroup excluding \(w\). Intersect it with \(J\), and then take the intersection of all subgroups of \(H\) of index at most the index of that intersection. There are finitely many such subgroups, since \(H\) is finitely generated and each subgroup of given finite index is a point stabilizer in a coset action of bounded degree. We obtain a characteristic finite-index subgroup \(N\) with \(N\subset J\) and \(w\notin N\). In particular \(N\) is normal and invariant under every \(\lambda_a\).

The two group laws descend to \(H/N\). For the second law, if \(a'=an\) with \(n\in N\), then \(a'=a\circ\lambda_a^{-1}(n)\) and \(\lambda_{\lambda_a^{-1}(n)}=\mathrm{id}\), so \(\lambda_{a'}=\lambda_a\). Changing \(b\) by an element of \(N\) likewise does not change the coset of \(a\lambda_a(b)\), by lambda-invariance of \(N\). Thus the quotient operation is well-defined, is a group law as the image of the original law, and the brace identity descends. The quotient is a finite brace detecting \(w\). Applying this to a difference of two elements separates them.
\end{proof}

\paragraph{Relation to finite-index results.}
The preceding lemma also follows from Cascella, Properzi and Van Antwerpen \cite[Proposition~3.2]{CPVA} with one extra observation. Let \(A\) be the intersection of the separating additive subgroup with \(J=\ker\lambda\). This is a subbrace: the laws agree on \(J\). It has finite index in both groups, since \(J\) has finite index in both and the two indices of \(A\) in \(J\) coincide. The cited proposition gives a strong left ideal \(L\subseteq A\) of finite index, hence an additively normal, lambda-invariant subgroup. Here \(L\) is an ideal: for \(\ell\in L\) we have \(\lambda_\ell=\mathrm{id}\), so
\[
 b\circ\ell\circ b^{\circ-1}
  = b\lambda_b(\ell)\lambda_b(b^{\circ-1})
  = b\lambda_b(\ell)b^{-1}\in L.
\]
Thus \(H/L\) detects \(w\). The restriction to \(\ker\lambda\) matters: an arbitrary finite-index subbrace need not contain an ideal of finite index \cite[proof of Lemma~4.5 and Corollary~4.6]{DMF}.

\begin{theorem}\label{free:resfinite}
The free skew left brace and the free biquandle on any nonempty set \(X\) are residually finite in their respective categories. In particular any biquandle identity that holds in all finite biquandles holds in all biquandles.
\end{theorem}
\begin{proof}
First suppose \(X\) is finite and nonempty. For two distinct elements of the brace \(H=F(S_X)\), choose a finite stage of the table construction containing all basis symbols in their reduced words. Its complete record of prescribed entries is a finite partial table. By Lemma~\ref{free:finitetable}, embed this finite record into a finite diagonal table \(T\). The free table map \(S_X\to T\) extending the inclusion of the original generators agrees with the prescribed symbol inclusion throughout the selected stage: in each of the three phases the value of the fresh symbol is forced by the corresponding table operation, and its designated image already satisfies that entry in \(T\). By Proposition~\ref{free:bracecomparison}, the resulting brace map \(H\to F(T)\) is the additive group homomorphism induced by this table map. The two reduced words remain distinct, since their basis symbols have distinct images in \(T\). Lemma~\ref{free:finitequotient} supplies a further finite brace quotient separating them.

For the free biquandle take the same construction for the two distinct basis conjugates in \(H\). The composite brace map restricts to a morphism of biquandles into the canonical biquandle of the finite brace; distinctness is preserved. For arbitrary \(X\), each element of either free object is given by a term using finitely many generators: this follows from the table construction and the group-word descriptions (or the established universal properties). Two elements therefore come from a common finite nonempty subset \(Y\subset X\). The inclusion of the free object on \(Y\) has a retraction induced by any map \(X\to Y\) fixing \(Y\). Its distinct elements can be separated by a finite target as above; compose with the retraction. Empty-generator cases, when admitted, are trivial. Finally a failure of a biquandle identity gives distinct evaluations of its two terms in the free biquandle on its finitely many variables, and hence a finite counterexample.
\end{proof}
Residual finiteness of free quandles was established by Bardakov--Singh--Singh \cite{BSS19}; it alone does not give finite biquandle quotients preserving the additional operations. The finite approximation here is a direct consequence of the table and cocycle constructions plus ordinary residual finiteness of free groups. It does not assert residual finiteness of every brace or every biquandle, nor that the finite separating target lies in a fixed nilpotence class. In particular \cite[Theorem~5.4]{JLP26} concerns the free object in the class of skew braces of right nilpotency class at most a fixed \(n\), whereas Theorem~\ref{free:resfinite} concerns the unrestricted free brace. Residual finiteness of a restricted free object alone does not ensure that its quotient map detects a given pair of distinct elements of the unrestricted free object.

\begin{corollary}
On a finite nonempty generating set, the free skew left brace and the free biquandle are Hopfian.
\end{corollary}
\begin{proof}
This is the standard finite-generation consequence of residual finiteness; see \cite[Theorem~2.12]{JLP26} for skew braces. Let \(\phi:M\to M\) be a surjective endomorphism of either object. For any finite target \(T\) in the same category, precomposition by \(\phi\) is injective on the finite set \(\operatorname{Hom}(M,T)\), hence bijective. If \(\phi(a)=\phi(b)\), every map to every finite target therefore identifies \(a,b\). Theorem~\ref{free:resfinite} gives \(a=b\).
\end{proof}
\section{Problem 28B: a marked geometric model of the fundamental biquandle}\label{sec:geometry}

The second question of Problem 28 asks for a topological explanation of the fundamental biquandle. The model below uses the complement of an actual lifted link in a covering of its supporting surface. The marking, obtained from a diagram presentation, is part of the construction. We treat knots as requested in the survey and allow several link components. We do not assert that the unmarked original exterior alone determines the fundamental biquandle.

Let \(D\) be a finite generic projection of an oriented link \(K\subset F\times(0,1)\), where \(F\) is a compact oriented supporting surface. Let \(B=BQ(D)\) be the biquandle presented by its semiarcs, and \(Q(B)\) its associated quandle as in Lemma~\ref{free:characterization}. At a crossing use the normal-side convention of \cite{bns22,IT}: if \(a,b\) are the normal-side under- and over-inputs and \(c,d\) the corresponding outputs, the relations are
\[
 c=\beta_b(a*b),\qquad d=\beta_a(b).
\]
The two inputs need not be the two oriented incoming ends.

\subsection{The diagram brace and its sheet group}
We first construct the marking without computing \(B\). Write the additive group of a skew left brace multiplicatively (juxtaposition), its other group law as \(\circ\), and \(\lambda_g(h)=g^{-1}(g\circ h)\). Start with the free skew left brace on the semiarc set \(X\) (the two group laws, their inverse operations and the brace identity give an equational presentation). Denote its generators by \(e_x\). Impose, for every normal-side crossing,
\begin{equation}\label{geom:brace-presentation}
 e_d=\lambda_{e_a}^{-1}(e_b),\qquad
 e_c=\lambda_{e_b}^{-1}(e_b^{-1}e_a e_b).
\end{equation}
Let \(E_D\) be the resulting presented brace, \(G=(E_D,\circ)\), and let \(1\) denote the common identity. In subscripts of lifted generators and deck transformations below, products and inverses in \(G\) use \(\circ\). Products inside conjugation expressions in the additive group use juxtaposition. The relations imply
\[
 e_a\circ e_d=e_a e_b=e_b\circ e_c.
\]
Thus the sheet transitions used below are already determined by this diagram presentation, not by a known set of fundamental biquandle elements. This construction is a presentation, not a claim of a finite normal form for the brace.

For the comparison proof only, let \(B=BQ(D)\). We recall why \(E_D\) is its structure brace. On any skew left brace \(E\), the conjugation quandle \(a*b=b^{-1}ab\) and \(\beta_b=\lambda_b^{-1}\) satisfy the characterization of Lemma~\ref{free:characterization}: the identity \(b\circ\beta_b(a*b)=a\circ\beta_a(b)=ab\) gives the structure identity, and \(b\mapsto\beta_b(b)=(b^{\circ-1})^{-1}\) is bijective. The resulting switch is the canonical brace solution. Consequently homomorphisms from the presented brace \(E_D\) to \(E\) correspond exactly to biquandle maps from \(B\) to this canonical biquandle, by the crossing equations \eqref{geom:brace-presentation} and the two universal properties.

For a nondegenerate solution the multiplicative structure group carries the canonical structure brace by \cite[Definition 3.4, Lemma 3.6 and Theorem 3.7]{Bachiller}. Its canonical map from the solution has the same universal property: a solution map into a brace extends multiplicatively by the structure-group relations and additively by the derived-group relations, and the two extensions coincide under the bijective cocycle (on generators and their multiplicative words, using the equivariance of the lambda actions). In our switch convention \(r(a,\beta_a(b))=(b,\beta_b(a*b))\); the derived relation is \(e_a e_b=e_b e_{a*b}\). Hence the additive group is the associated group of \(Q(B)\). This yields an isomorphism of the two representing braces identifying the semiarc generators. In particular we may use the multiplicative structure-group presentation
\[
 G=\langle e_b,\ b\in B\mid e_a\circ e_{\beta_a(b)}=e_b\circ e_{\beta_b(a*b)}\rangle
\]
in the comparison proof. The action on the first coordinate extends to \(L:G\to\Aut(Q(B))\), \(L_{e_b}=\beta_b^{-1}\), by the identity of Lemma~\ref{free:characterization}. Moreover
\begin{equation}\label{geom:equivariance}
 e_{L_g(b)}=\lambda_g(e_b).
\end{equation}
This holds on generators by the canonical solution map and then on all of \(G\) by the action laws. Neither \(b\mapsto e_b\) nor \(L\) is assumed injective. The symbols \(e_b\) for general \(b\) are used only in the verification, not to define the geometric marking.

\subsection{Unfolding the presentation}
Let \(C\) be the quandle on generators \(x_g\) for each diagram semiarc \(x\) and \(g\in G\), with relations, for each crossing and \(g\),
\begin{equation}\label{geom:unfold}
 b_g=d_{g e_a},\qquad a_g*b_g=c_{g e_b}.
\end{equation}
The left action \(T_h(x_g)=x_{hg}\) respects all relations. The map \(p:C\to Q(B)\), \(p(x_g)=L_g(x)\), respects the two relations since \(L_{e_a}(d)=b\) and \(L_{e_b}(c)=a*b\), and satisfies \(pT_h=L_hp\).

\begin{lemma}\label{geom:algebra}
The maps \(\alpha_y=T_{e_{p(y)}^{-1}}\) form a biquandle structure on \(C\). With this structure \(p:C\to B\) is a biquandle isomorphism.
\end{lemma}
\begin{proof}
We have \(p\alpha_y=\beta_{p(y)}p\). For \(u,v\in C\), set \(a=p(u)\), \(b=p(v)\). The relation \(e_a\circ e_{\beta_a(b)}=e_b\circ e_{\beta_b(a*b)}\), inverted, proves
\(\alpha_{\alpha_v(u*v)}\alpha_v=\alpha_{\alpha_u(v)}\alpha_u\).
For \(w\in C\), put \(b=D_B^{-1}(p(w))\), where \(D_B(b)=\beta_b(b)\). The element \(T_{e_b}w\) has \(p\)-image \(b\), so its image under the diagonal map \(y\mapsto\alpha_y(y)\) is \(w\). Conversely every preimage has \(p\)-image \(b\) and hence is \(T_{e_b}w\). The characterization in Lemma~\ref{free:characterization} now gives the biquandle structure, and \(p\) preserves it.

At a crossing in the identity sheet, \eqref{geom:unfold} gives
\(\alpha_{a_1}(b_1)=d_1\) and
\(\alpha_{b_1}(a_1*b_1)=c_1\).
Thus \(x\mapsto x_1\) extends to a biquandle map \(h:B\to C\).
The composite \(ph\) fixes all diagram generators and is the identity.
Since \(h\) preserves the structure maps and their inverses,
\(hL_{e_b}=T_{e_b}h\) for all \(b\in B\), and hence \(hL_g=T_gh\)
for every \(g\in G\). In particular \(hp(x_g)=T_g(x_1)=x_g\).
These generators generate \(C\) as a quandle, proving \(hp=\mathrm{id}_C\).
\end{proof}

\subsection{The covering surface and lifted link}
Make copies of each complementary region of the projection indexed by \(G\). Crossing a semiarc labeled \(x\) in its positive normal direction changes sheet \(g\) to \(ge_x\); the negative crossing uses the inverse. The consistency condition at a crossing is exactly \(e_a\circ e_d=e_b\circ e_c\): the two routes from the normal-side input quadrant to the opposite quadrant cross \(a,d\) and \(b,c\), respectively. Thus the four quadrants glue to an ordinary disk in each sheet; along a semiarc the two half-disks glue by a bijection. This gives a covering \(\widehat F\to F\), allowing disconnected covers and nondisk complementary regions. The designated left \(G\)-action commutes with the transition maps and is regular on each fiber. It need not be the full group of deck transformations.

Let \(\widehat K\) be the full preimage of \(K\) in \(\widehat F\times I\). Its projection is locally finite, and its components can be circles or properly embedded lines. With reference paths indexed by the specified normal-side region, the ordinary quandle crossing relations of this lifted diagram are precisely \eqref{geom:unfold}: the lifted overstrand continues from \(b_g\) to \(d_{ge_a}\), and the lifted understrand goes from \(a_g\) to \(c_{ge_b}\). The normal-side convention chooses the usual meridian sign in the understrand relation.

Choose a tubular neighborhood \(N(\widehat K)\) pulled back from a neighborhood of \(K\). Put
\[
 W=\big((\widehat F\times I)\setminus\operatorname{int}N(\widehat K)\big)/
       (\widehat F\times\{1\}),\qquad Y=\partial N(\widehat K).
\]
All upper boundary components are collapsed to one common basepoint \(o\). We use the CW quotient topology, not a metric compactification. Let \(P\) consist of paths from \(Y\) to \(o\) modulo homotopy with initial point free to move in \(Y\) and terminal point fixed. Its right quandle operation is concatenation by the based positive meridian \(\mu_y\) transported along \(y\):
\(x*y=x\cdot\mu_y\). The orientation of the link fixes the meridian convention.

\begin{lemma}\label{geom:wirtinger}
The relative-path quandle \(P\) is the quandle of the locally finite lifted diagram, with presentation \eqref{geom:unfold}. The based fundamental group \(H=\pi_1(W,o)\) has the corresponding Wirtinger group presentation.
\end{lemma}
\begin{proof}
We spell out the locally finite extension of the geometric Wirtinger argument (compare the finite surface case in \cite[Theorem 25]{Winter}). Decompose the compact base into crossing disks, one-strand strips and empty disk pieces, subdividing seams so that they contain at most one transverse intersection with a strand. A component with no crossings can be cut at dummy seams. Lift the decomposition. Choose compatible CW structures and tubes. In the quotient, each block contains the common apex \(o\). An empty block is contractible by vertical contraction, a one-strand block has group \(\mathbb Z\), and a crossing block has group free on two meridians, by the usual local tangle calculation. Collapsing the upper disk in each such block does not change its fundamental group. An overlap along a seam is contractible if empty and has meridian group \(\mathbb Z\) if punctured; vertex overlaps are contractible. Multiple seams meet at the common apex. The usual vertical reference paths in a crossing block give equal overstrand meridians. For the sign, take the overstrand along the negative second coordinate, with positive planar normal along the first coordinate (\cite[Figure~2]{IT}). The loop $a^{-1}\delta c$, where $\delta$ joins the initial points of the understrand reference paths along its tube, runs down on the negative side, across below the overstrand, and up on the positive side, closing in the top disk before its collapse. This is a positive meridian $m_b$: the ordered first-coordinate and height directions orient the transverse disk by the overstrand tangent. Thus $\delta c=a m_b$ up to homotopy, giving $c=a\cdot m_b$ for relative paths. Reversing the understrand orientation does not change the normal-side ordering. Consequently the local relations are \(m_d=m_b\) and \(m_c=m_b^{-1}m_am_b\) with the normal-side indexing. Van Kampen on finite unions of blocks identifies the seam meridians and introduces no other relations. In the infinite lift, a compact path or homotopy in the CW quotient lies in a finite subcomplex, hence in a finite union of blocks. Passing to the directed union gives exactly the asserted group presentation.

For the quandle assertion, equality of group presentations alone would not suffice. The relative path set is a right \(H\)-set, with one reference path for each local peripheral annulus piece. Any path is such a reference followed by a based loop. Equality is generated by the local meridian stabilizers and changes of reference along the peripheral boundary: subdivide the comparison path in \(Y\) into finitely many annulus paths and seam transfers. This accounts for a longitudinal stabilizer when a component closes, and adds no spurious closing relation when it is a line. The one-strand and crossing calculations above give exactly the right-\(H\)-set relations \(x m_x=x\), \(b=d\), \(a m_b=c\), with the indicated lifted indices.

For the presented quandle \(C\), its associated group has precisely the Wirtinger group presentation, by replacing each quandle relation with its conjugation relation. Its canonical right action by translations is therefore an action of \(H\), satisfying these right-\(H\)-set relations. Sending the reference paths to the corresponding generators defines an equivariant map \(P\to C\) preserving the meridian augmentation and thus the quandle operation. In the reverse direction, the path references satisfy the quandle presentation and define \(C\to P\). The composites fix all generators. The references generate \(P\) under quandle operations and inverse right translations because their meridians generate \(H\), so both composites are identities. No injectivity of the meridian augmentation is used.
\end{proof}

\subsection{The two geometric operations}
Define a marking homomorphism
\[
 \theta:\pi_1(W,o)\longrightarrow (E_D,\text{additive group}),
 \qquad m_{x_g}\longmapsto\lambda_g(e_x).
\]
Here \(m_{x_g}\) is the transported positive meridian of the reference path \(x_g\). The Wirtinger relations are respected: the overstrand equality follows from \(\lambda_{e_a}(e_d)=e_b\), and the understrand conjugation relation follows from \(\lambda_{e_b}(e_c)=e_b^{-1}e_a e_b\), applying the automorphism \(\lambda_g\) in each case. Thus the group presentation of Lemma~\ref{geom:wirtinger} defines \(\theta\) without an evaluation in \(B\). In fact this is the usual meridian marking with values in the presented brace; no injectivity of \(\theta\) is needed here.

For a relative path \(y\in P\), let \(j(y)=\theta(\mu_y)\), regarding the resulting element also as an element of \(G\) by the two group structures of \(E_D\). Define the operations by
\begin{equation}\label{geom:ops}
 x\mathbin{\overline{*}}y=T_{j(y)^{\circ-1}}(x),\qquad
 x\mathbin{\underline{*}}y=T_{j(y)^{\circ-1}}(x*y).
\end{equation}
All data on the right are available from the lifted exterior, its meridians, the diagram brace \eqref{geom:brace-presentation}, and the designated deck action. The transported meridian is independent of the chosen path representative, by the oriented peripheral boundary condition.

To verify these operations, identify \(P=C\) by Lemma~\ref{geom:wirtinger}. The map \(j\) is a quandle map to the additive conjugation quandle of \(E_D\). On reference paths, \eqref{geom:equivariance} gives \(j(x_g)=e_{L_g(x)}=e_{p(x_g)}\). Both \(j\) and the map \(y\mapsto e_{p(y)}\) are quandle homomorphisms; the latter assertion uses the derived-group relation above. Since the reference paths generate \(P\), they agree everywhere. The operations \eqref{geom:ops} are therefore exactly those in Lemma~\ref{geom:algebra}. This argument avoids defining the operations by evaluating paths in a previously constructed fundamental biquandle.

\begin{theorem}\label{geom:main}
For every finite oriented classical or virtual link diagram, its fundamental biquandle is isomorphic to the marked relative-path biquandle \eqref{geom:ops} of the full lifted link exterior. The same universal property holds for historical weak and strong targets.
\end{theorem}
\begin{proof}
Combine Lemmas~\ref{geom:algebra} and \ref{geom:wirtinger}; the last assertion follows from Theorem~\ref{thm:main} and the equality of categories.
\end{proof}

\subsection{Example: the crossingless unknot}
Take the standard diagram with one semiarc \(x\) on \(S^2\). The brace \(E_D\) is the free skew left brace on \(e_x\), with no crossing relations. Its multiplicative group \(G\) is countable (the brace is generated by a single element in a finite signature) and infinite: mapping \(e_x\) to \(1\) in the trivial brace on \(\mathbb Z\) gives a surjection onto the infinite cyclic multiplicative group. The covering of \(S^2\) is a disjoint union of spheres indexed by \(G\). Each lifted sphere contains a single crossingless unknot, and the collapsed-top relative-path quandle is free on the references \(x_g\), by Lemma~\ref{geom:wirtinger}. In particular \(x_1\) and \(x_{e_x^{\circ-1}}\) are distinct quandle generators. Since \(j(x_1)=e_x\),
\[
 x_1\mathbin{\overline{*}}x_1=x_{e_x^{\circ-1}}\ne x_1 .
\]
Thus the second operation is not lost even in the crossingless case, and the model has infinitely many path classes. In contrast, the ordinary fundamental quandle of the original unknot has one element. This example does not identify our marked pair with Horvat's construction: it illustrates concretely the information retained by the sheet structure.

\subsection{Changes of diagram and stabilization}
For a Reidemeister move the usual unique transport of the universal colors identifies the fundamental biquandles and therefore their structure groups and actions. Under this identification the sheet transitions outside the move disk agree. Coverings of a disk are trivial; the boundary identification extends over the disk. Lifting the isotopy simultaneously over the locally finite collection of lifted disks preserves the peripheral marking and gives the corresponding isomorphism of path biquandles. An orientation-preserving surface homeomorphism similarly transports the construction.

For stabilization away from the projection, two disks in arbitrary complementary regions may be removed and their boundary circles joined by an annulus. On the cover this replaces the families of disk blocks by annulus blocks with a matching of their boundary sheets. There is no strand in these blocks. The disk blocks and the annulus blocks, after upper-boundary collapse, are contractible, by vertical contraction. Their attaching subspaces are, respectively, a cone on a circle and a wedge of two such cones at the apex, also contractible. Since these are CW subcomplex inclusions, each block strongly deformation retracts onto its attaching subspace. Apply the retractions equivariantly on all lifts, fixing the common outside exterior, the peripheral boundary and the apex. The CW topology ensures continuity of these simultaneous homotopies. Both collapsed-top exteriors thus retract to the same outside exterior, giving an equivariant homotopy equivalence of marked pairs. This argument does not require the covering connectivity or monodromy on new cycles to remain unchanged.

These constructions concern the indicated elementary moves; they do not prove triviality of all coloring monodromy along loops of moves.

\subsection{Comparison through the universal colouring functor}
Nikonov \cite[Section~10.3, Example~34 and Theorem~22]{Nikonov} uses homotopy classes of based semiarc and region probes of a tangle in \(F\times I\), with an action of \(\pi_1(F)\). To extract the ordinary representing object from this result, consider the biquandle \(U\) presented by one generator for each based semiarc probe class, imposing the relations for every defined biquandloid operation and identifying each generator with its translates by this \(\pi_1(F)\)-action. In an ordinary biquandle target \(C\), regarded as a biquandloid with one region value, all region constraints are automatic. By the presentation of \(U\), its homomorphisms to \(C\) are precisely the invariant probe homomorphisms in Nikonov's theorem. The bijection with diagram colourings is natural under postcomposition by a morphism \(C\to C'\): the probe evaluation is computed by transporting a colouring along diagram moves, and these transports commute with homomorphisms.

Consequently, for the fixed surface diagram \(D\),
\[
 \operatorname{Hom}(U,C)\ \cong\ \operatorname{Col}_{C}(D)\
 \cong\ \operatorname{Hom}(P,C),
\]
where \(P\) carries the marked operations \eqref{geom:ops}. The second bijection uses Theorem~\ref{geom:main}. One may describe the mutually inverse maps without invoking an abstract Yoneda argument: a reference semiarc path \(x_1\) in \(P\) maps to the class in \(U\) of the corresponding vertical semiarc probe, based by any path in \(F\) (the relation for \(\pi_1(F)\) removes the choice). In the other direction the universal \(P\)-colouring of \(D\) extends to an invariant probe colouring by the transport construction in the proof of Nikonov's Theorem~22. This defines a map \(U\to P\) by evaluation on probe generators. Both composites induce the identity universal colouring; the two natural bijections imply that they are identities. This is an algebraic comparison of the representing objects, not a geometric identification of their probe spaces or deck groups. In particular the \(\pi_1(F)\)-action in Nikonov's construction must not be identified with the group \(G\) of our marked covering. The universal-completion interpretation of the original topological question therefore follows from earlier work. What distinguishes our presentation is the use of ordinary relative paths together with a specified marking.

\paragraph{Scope and prior work.}
Horvat \cite[Corollary~4.2]{Horvat} constructs a topological biquandle which is a quotient of the fundamental one; Ishikawa and Tanaka \cite[p.~5 and Appendix~A]{IT} compare these constructions and give reconstruction from the fundamental quandle for classical links. Ishikawa's adjunction \cite{ish20}, Winter's surface-exterior quandle \cite{Winter}, and the structure-group and coset machinery of Bachiller \cite{Bachiller} are important prior inputs. Nikonov's topological biquandloids \cite{Nikonov} supply another geometric framework for coloring invariants. Our surface-cover model uses ordinary relative path equality. Its marking is specified by the semiarc brace presentation and meridian homomorphism, independently of computing \(B\). This removes the need to use the unknown biquandle as input, but the stronger request for an unmarked, diagram-independent model solely in the original exterior is not addressed; we have not constructed a direct geometric equivalence between the probe and lifted-exterior spaces. In particular we make no claim that the resulting fundamental biquandle is a complete invariant of virtual knots.
\section{Problem 28C: free partial biquandles}\label{sec:partial}
The third question in Problem 28 of \cite{FIKM} asks whether free partial biquandles exist, suggesting a negative answer. The partial-switch convention in Fenn \cite[Sections 6--7]{FTrefoils} requires invertible partial actions, an invertible partial switch, a sideways bijection preserving the entire diagonal bijectively, and the partial braid relation. Unlike the total weak case, the partial category depends essentially on what is required of its morphisms. We state these conventions explicitly rather than attributing an unstated choice to the original authors. More precisely, the opening paragraph of Fenn's Section~6 (pp.~9--10 of the arXiv version, \href{https://arxiv.org/abs/1110.0582}{arXiv:1110.0582}) takes \(S:Y\to Y\) with \(Y\subseteq A^2\), but the subsequent inverse notation in B2 is written on \(A^2\). We read it as inverse on the specified domain \(Y\), as required for genuinely partial switches; B1 and its two unique-witness consequences specify the full diagonal. We impose B3 as equality of partial maps including equality of domains. This is an explicit precise interpretation of the partial axioms, not a claim that every possible formalization of the informal partial convention is equivalent.

Write \(Y_A\subseteq A^2\) for the switch domain and \(S_A:Y_A\to Y_A\) for the partial switch. Its sideways map takes \((a,u)\) to \((b,v)\) whenever \(S_A(a,b)=(u,v)\). Thus its diagonal restriction is a permutation \(k_A:A\to A\), and
\begin{equation}\label{partial:kink}
 S_A(a,b)=(a,b)\quad\Longleftrightarrow\quad b=k_A(a).
\end{equation}
In particular all these pairs are defined. A morphism preserving defined values is a function \(f:A\to B\) such that whenever \((a,b)\in Y_A\), the pair \((f(a),f(b))\) belongs to \(Y_B\) and
\[
 S_B(f(a),f(b))=(f\times f)(S_A(a,b)).
\]
No reflection of the domain is required. Such maps preserve \(k_A\) and its inverse by uniqueness of the fixed pairs. If inverses and the sideways operation are included explicitly in the signature, the same maps preserve them wherever defined by their defining identities and uniqueness.

\begin{theorem}\label{partial:free}
In the category just described, the free partial biquandle on a nonempty set \(X\) has carrier \(A=X\times\mathbb Z\), with
\[
 k(x,n)=(x,n+1),\qquad
 Y_A=\{(a,k(a)):a\in A\},\qquad
 S_A=\mathrm{id}_{Y_A}.
\]
The universal generating map is \(x\mapsto(x,0)\).
\end{theorem}
\begin{proof}
Both partial action families have singleton domains and singleton images for each fixed input; their maps are partial bijections. The switch is its own inverse. The sideways map is defined on precisely the full diagonal and maps \((a,a)\) to \((k(a),k(a))\), hence is bijective and preserves the diagonal in both directions. Each braid composite is an identity map on the same domain
\[
 \{(a,k(a),k^2(a)):a\in A\}.
\]
Indeed the composites are defined precisely when both adjacent pairs belong to \(Y_A\), because the switch is an identity wherever defined. Thus the partial braid relation holds even with equality of the domains of the two composites.

For any target \(B\) and any assignment \(f:X\to B\), a morphism extending \(f\) must take \((x,n)\) to \(k_B^n(f(x))\), by preservation of the kink permutation in both directions. Conversely this formula preserves every defined pair and its switch value by \eqref{partial:kink}. It gives the unique extension, proving the universal property.
\end{proof}

More generally the same construction on any permutation set \((A,k)\) defines a fully faithful functor \(M\) left adjoint to the kink-permutation functor: a map from \(M(A,k)\) to a partial biquandle \(B\) is precisely a function commuting with the two permutations. The theorem is the composite with the free permutation-set functor. The free partial object therefore exists without needing a choice of admissible pairs between distinct generators. If empty carriers are admitted the formula also gives the free object on the empty set.

\begin{corollary}\label{partial:completion}
The free partial object above extends to a total biquandle on its own carrier. Its universal total completion is the free total biquandle \(\FB(X)\) of Problem 28A, and its canonical map into that completion is injective.
\end{corollary}
\begin{proof}
The formula
\[
 S_{\mathrm{tot}}(a,b)=(k^{-1}(b),k(a))
\]
extends the partial switch. It is an involution with bijective translations and the specified fixed pairs. Each of the two braid words sends \((a,b,c)\) to \((k^{-2}(c),b,k^2(a))\). It is therefore a total biquandle in the historical sense. Restriction along \(X\to A\) identifies the maps \(A\to B\) to any total target with all assignments \(X\to B\). The free total biquandle represents the same functor of total targets, proving the universal completion assertion. The map \(A\to\FB(X)\) is injective because its composite with the total extension map \(\FB(X)\to (A,S_{\mathrm{tot}})\) extending the generators is the identity on \(A\).
\end{proof}

The extension on \(A\) is not itself the universal total completion. Indeed its switch is involutive. In \(\FB(X)\) the associated quandle is free on \(S_X\), which has at least two elements even for a single generator. Conjugation of one basis element by another is nontrivial. Thus \(a*u\ne a\) for some \(a,u\); by \eqref{free:switch} the first coordinate of \(r^2(a,L_a^{-1}(u))\) is \(a*u\), so this switch is not involutive.

\begin{theorem}\label{partial:negative}
If morphisms are also required to reflect the switch domain, there is no free partial biquandle on any nonempty generator set \(X\).
\end{theorem}
\begin{proof}
Use two targets: the one-point total biquandle and the two-point minimal partial biquandle \(M(A,k)\), where \(k\) interchanges its two points. Let \(u\) be the image of any generator under the putative universal map \(X\to A\). Every assignment into the first target sends \((u,u)\) under its extension to an admissible pair. Domain reflection forces \((u,u)\in Y_A\). But every assignment into the second target would send \((u,u)\) to a nonadmissible pair, contradicting preservation of defined values. This contradiction proves the assertion. For reflection of the sideways domain alone, use the pair \((u,k_A(u))\) in the putative free object instead. In the one-point target its image lies on the diagonal, whereas in the two-point minimal target with transposition kink it lies off the diagonal. Both sideways domains are exactly the diagonal. Reflection for the first target and preservation for the second again contradict one another.
\end{proof}

\begin{corollary}
If the objects are required to be finite, there is no free partial biquandle on a nonempty finite generator set. If morphisms must be injective, there is no free partial biquandle on a nonempty generator set even with respect to injective generator assignments.
\end{corollary}
\begin{proof}
In a finite free object the kink orbit of a chosen generator would have a finite period \(m\). A finite minimal partial target with kink an \((m+1)\)-cycle admits a generator assignment, but no extension can preserve that period. For the injective version, consider the two permutation sets \(X\) with identity kink and \(X\times\mathbb Z\) with shift kink, using their minimal partial switches. The two injective generator assignments \(x\mapsto x\) and \(x\mapsto(x,0)\) would both have to extend injectively. The first extension forces every source generator to be kink-fixed by injectivity; the second sends it to a nonfixed point. This is impossible.
\end{proof}

\paragraph{Scope and priority.}
General free partial-model existence theorems, such as Palmgren and Vickers \cite[Theorem 29]{PV}, are prior art and are not claimed here. The concrete carrier, switch, universal map and completion in Theorem~\ref{partial:free} and Corollary~\ref{partial:completion} are direct constructions. The original problem does not explicitly specify reflection of definedness, finiteness, or restriction to the motivating doubles. The affirmative answer holds for ordinary defined-value-preserving maps in the partial-switch category specified above; the negative answer holds for the stated alternative. We do not claim that every partial biquandle embeds in a total one, nor a theorem about a new weak partial category with multivalued sideways maps. The total weak--strong theorem does not depend on, and cannot automatically be applied to, partial switches.

\section{How the six answers fit together}
\label{sec:question-status}
The distinction between existence, description and classification is essential here. We give the following comparison to specify what each construction adds to earlier work.

\paragraph{10A: split links versus knots.}
The split trefoil family in Theorem~\ref{thm:split-counterexample} follows from the symmetry already noted in \cite[Problem~10]{FIKM} and the coproduct property. It also follows from Traldi's observation about split factors \cite[p.~5]{Traldi} and the reconstruction results in \cite{ish20,IT}. Neither argument decides the corresponding problem for nonsplit virtual links or the one-component conjecture discussed in \cite[Section~1]{NS25}.

\paragraph{10B: from surjectivity to bijectivity.}
Jedli\v{c}ka and Pilitowska \cite[Corollary~3.4 of arXiv:2402.15652v3]{JP} obtain bijectivity of the solution from bijective local translations. For related one-sided conditions see \cite{CCS,CJAV}. The equational treatments in \cite{JPZ,JPZ2} already include local divisions. Theorem~\ref{thm:main} deals with the preceding step: under global injectivity and one-sided coverage by fixed pairs, surjective translations are bijective, even for an infinite set. The example in \cite{Stanovsky} shows why global injectivity matters. This conclusion concerns the historical total axioms, not every use of the word \emph{weak} (compare \cite{Winter}), nor arbitrary biracks without the fixed-pair hypothesis.

\paragraph{10C: a nonscalar parameter.}
Budden and Fenn \cite{BF} introduced the relation. The affine change of variables and the scalar Weyl-algebra techniques occur in \cite{FennQ,FennTuraev}. Theorem~\ref{thm:scalar-reps} is the invertible-generator restriction of known Weyl and quantum Weyl results, as detailed in Section~\ref{sec:scalar}. The noncommuting two-by-two matrix cases in characteristic different from two were studied in \cite{BF,BFHyperbolic}; this includes overlap with Theorem~\ref{thm:simple-spectrum}. In the universal algebra we keep the parameter nonscalar. Theorem~\ref{thm:skewlaurent} identifies the exact localization; Cohn's criteria \cite[pp.~165, 447, 501]{CohnFIR} and finite matrix evaluations \cite{KVV12,Volcic18} enter at distinct stages. Theorem~\ref{thm:allchar} and Corollary~\ref{thm:allfield-simple} apply over arbitrary fields. These results do not classify all simple modules for repeated eigenvalues of \(B\), determine all prime or primitive ideals, or decide the completeness of linear knot invariants.

\paragraph{28A: an explicit model and finite quotients.}
Free biquandles already occur in \cite[Definition~2.5]{Horvat}; existence follows from Ishikawa's adjunction \cite{ish20} or from equational term models. Kim, Lee and Sheikh \cite[Section~4]{kls25} construct free dibiquandles. With matching signatures, imposing equality of the two compatible structures gives the ordinary free object by the universal property; this observation does not identify a basis of the associated quandle. Theorem~\ref{free:main} and Corollaries~\ref{free:associated} and~\ref{free:algorithm} give such a basis and a word algorithm, addressing the question after Proposition~4.24 of \cite{bns22}.

Earlier constructions of free skew braces include \cite[Theorem~1.3]{Orza20} and \cite[Theorem~4.7]{Pompili22}. The passage from a diagonal table to two free group laws uses the post-group construction of \cite[Theorem~12 and Proposition~14]{post24}. The abstract description of the free injective solution by conjugates in a free brace is due to \cite[Theorems~3.7, 3.11 and Proposition~3.12]{JLP26}. Proposition~\ref{free:bracecomparison} relates our model to that description. The universal property in Theorem~\ref{free:main} allows \emph{all} biquandle targets.

The group-freeness question in \cite[Section~1]{JLP26} thus has an answer by composition of earlier machinery with Lemma~\ref{free:table}: each group is free on \(S_X\), not on the original generators \(X\). For the residual-finiteness question the additional step is finite table completion, followed by separation in a finite brace quotient. Theorem~\ref{free:resfinite} applies without a bound on right nilpotency. We obtain neither a Nielsen--Schreier theorem for subbraces nor an explicit model of the unrestricted free non-degenerate bijective braid solution. The size of finite separating targets and the complexity of word comparison merit further study.

\paragraph{28B: the role of the marking.}
For ribbon surface knots see Ashihara \cite{Ashihara14}; reconstruction for classical and surface links is due to Ishikawa \cite{ish20}. Horvat's direct path model \cite[Corollary~4.2]{Horvat} yields a quotient that need not be isomorphic to the fundamental biquandle even for the unknot \cite[Appendix~A]{IT}. Nikonov's topological biquandloid represents invariant colourings \cite[Section~10.3, Theorem~22]{Nikonov}. For ordinary targets its completion modulo the surface-group action represents the same functor as our marked path model. Theorem~\ref{geom:main} uses a specific lifted exterior, deck action and meridian marking. It does not identify the two geometric spaces. Whether an analogous relative-path construction can dispense with the marking in the original exterior is a separate question.

\paragraph{28C: partial operations.}
The general framework of free models for partial Horn theories is due to Palmgren and Vickers \cite[Theorem~29]{PV}. With maps preserving defined values, one may use partial switches, inverse and sideways operations, total kink operations and conditional equations for the partial braid relation. Theorem~\ref{partial:free} and Corollary~\ref{partial:completion} give an explicit free object and its total completion. Theorem~\ref{partial:negative} changes the morphisms, which explains the opposite conclusion. The original survey does not require the objects to arise from a specified doubling construction. Freeness within such a subclass and the existence of total embeddings for arbitrary partial switches are not established here.

\section*{Research provenance}
AI systems, including OpenAI ChatGPT, assisted substantially with the mathematical arguments, literature searches, drafting, comparison with prior results and revision. The comparison with earlier work is not exhaustive. These are mathematical proofs, not formally verified certificates; no independent specialist review is claimed.

\begingroup\raggedright
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\endgroup
\end{document}